\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Chowla averages with only the constant term varying},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\cP}{\mathcal P}

\newcommand{\pmone}{\{-1,1\}}

\newcommand{\cI}{\mathcal I}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cG}{\mathcal G}
\newcommand{\cR}{\mathcal R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\wh}{\widehat}

\DeclareMathOperator{\rad}{rad}

\newcommand{\lp}{\log^+}

\newcommand{\normT}[1]{\|#1\|_{\T}}

\newcommand{\floor}[1]{\lfloor#1\rfloor}
\begin{document}
\begin{center}
{\LARGE\bfseries Chowla averages with only\\[3pt]
the constant term varying\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
For how many positive integers $h$ can the Liouville function
have a large mean on $n^2+h$? We show that, outside a set of
$h$ with finite reciprocal sum, this mean tends to zero
uniformly for sums up to $x$ with $h^{1/5}\le x\le h$.
We can also restrict $n$ to primes and normalise by their
number up to $x$. Both conclusions leave open the limit as $x$ tends to infinity for a
fixed $h$.

For a fixed integral polynomial $P$ of degree $d\ge2$ with
positive leading coefficient, we average over $H$ consecutive
translations of $P$. On $N<n\le2N$, every fixed finite
moment norm of the mean is bounded by a constant times
$(1+\log^+(N^{d-1}/H))/\log N$ for $1\le H\le N^d$
and a specified range of origins. We prove a tail bound
including a maximum over subintervals, and obtain the same
results for the M\"obius function.

We separate a sieve majorant before testing the translation
weight against exponential phases. The remaining sums involve
two prime dilations of the polynomial and a sampling problem
for short intervals. A construction using large prime factors
shows that the moment bound has the right order in a class of
completely multiplicative signs with strong bounds for their
twisted Dirichlet series.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How many translates can have a large mean?}\label{sec:question}

The polynomials $n^2+1,n^2+2,\ldots,n^2+H$ are all
irreducible over $\mathbb Q$.  Write $\lambda(m)=(-1)^{\Omega(m)}$,
where $\Omega$ counts prime factors with multiplicity.
The polynomial Chowla conjecture predicts that, for each fixed
positive $h$, the two signs of $\lambda(n^2+h)$ occur equally
often in the limit.  We study what happens when the only
coefficient we can average over is $h$.

Taking the mean over $h$ inside the sum over $n$ gives an
average of sums on ordinary intervals.  For our question we
have to take the absolute value \emph{before} averaging over $h$.
For instance, opposite biases for odd and even $h$ could cancel
in the first average.  We prove the following result.

\begin{thm}\label{thm:opening}
Let $|a_n|\le 1$ be any fixed complex sequence.  Outside a set
$\cE$ of positive integers with $\sum_{h\in\cE}1/h<\infty$,
we have, as $h\to\infty$,
\begin{equation}\label{eq:square}
 \sup_{h^{1/5}\le x\le h}
 \frac1x\abs{\sum_{1\le n\le x} a_n\lambda(n^2+h)}
       \ll \frac{(\log\log h)^2}{\log h}.
\end{equation}
The same estimate holds with
$\pi(x)^{-1}\abs{\sum_{p\le x} a_p\lambda(p^2+h)}$
inside the supremum, where $p$ runs over primes and
$\pi(x)$ is their counting function.
The exceptional set may be chosen so that
$\sum_{h\in\cE}(\log(2h))^A/h<\infty$ for every $A>0$.
This also holds for M\"obius $\mu$.
\end{thm}

In particular both estimates hold for a set of relative
density one among the primes $h$. Indeed the number of exceptions in
$(H,2H]$ is $o_A(H/(\log H)^A)$ for every $A$.
The exceptional set can depend on the sequence.
Even without exceptions, the restriction $x\le h$ would
still prevent us from taking $x\to\infty$ at $h=1$.

\subsection{The distribution over translations}

Throughout the paper let $P\in\Z[x]$ have degree $d\ge2$ and
positive leading coefficient. Fix $C\ge1$. For a large integer $N$
put
\[
 I=(N,2N]\cap\Z,\qquad M=N^d,\qquad L=N^{d-1}.
\]
Thus $P(n)\asymp_P M$ and $P(n+1)-P(n)\asymp_P L$ on $I$.
Let $J$ be an interval of $H$ consecutive integers contained in
\begin{equation}\label{eq:origin}
                       [-CL,C\max(H,L)] .
\end{equation}
All $P(n)+h$ under consideration are positive for large $N$.
We use the uniform probability measure on $J$.  Write
\[
 C_h(f,a)=\frac{1}{N}\sum_{n\in I}a_n f(P(n)+h),
 \qquad D=\max(1,L/H).
\]
Here and below the weights $a_n$ have modulus at most one.
They may vary freely with the parameters $P,N,J$ and are
common to all $h\in J$. All logarithms are natural, and
$\lp y=\max(0,\log y)$ for $y>0$.

\begin{thm}\label{thm:tail}
Let $f=\lambda$ or $\mu$ and $1\le H\le M$. Suppose that
$\sum_{n\in I}|a_n|\le \sigma N$ with $0<\sigma\le1$.
Write
\[
  C_h^*(f,a)=\max_{I'\subset I}
       \frac1N\abs{\sum_{n\in I'}a_n f(P(n)+h)},
\]
where the maximum is over consecutive subintervals.
There is a constant $C_*>0$ depending only on $P,C$ such
that for every $A>0$ and $t\ge0$,
\begin{equation}\label{eq:tail}
 \Prob_{h\in J}\left\{\frac{C_h^*(f,a)}{\sigma}>
             C_*\frac{1+\log(D/\sigma)+t}{\log N}\right\}
    \ll_{A,P,C} e^{-t/2}+\frac{(\log N)^{-A}}\sigma .
\end{equation}
In particular, for every fixed $1\le r<\infty$,
\begin{equation}\label{eq:moment}
 \sup_a\left(\frac1H\sum_{h\in J}C_h^*(f,a)^r\right)^{1/r}
    \ll_{r,P,C} \frac{1+\log D}{\log N}.
\end{equation}
\end{thm}

The bound gives cancellation for $H\ge L N^{-o(1)}$.
For instance, when $P(n)=n^2$ and
$H=\floor{N\exp(-\sqrt{\log N})}$ the right side of
\eqref{eq:moment} is $O_r(1/\sqrt{\log N})$. For every fixed
$\eps>0$, the proportion with $|C_h|>\eps$ is then
$O_{\eps,A}((\log N)^{-A})$ for every $A$.
For $H=\floor{L N^{-\delta}}$ with $0<\delta\le d-1$ fixed,
\eqref{eq:moment} only gives $O_{r,P,C}(\delta+1/\log N)$.
We give a reason for this change in behaviour below.

Taking $\sigma=1$ handles arbitrary bounded row weights.
If $\sigma\ge(\log N)^{-B}$ for fixed $B$, the $r$-norm
of $C_h^*/\sigma$ is
$O_{P,C,r,B}((1+\log(D/\sigma))/\log N)$.
For primes in $I$ we can take $\sigma\asymp1/\log N$.
At $H=L$ this saves a factor of order
$\log N/\log\log N$ relative to their number.

For $r=1$ the left side of \eqref{eq:moment} with $C_h^*$
replaced by $|C_h|$ is exactly
\begin{equation}\label{eq:cut}
 \cB_f(P,N,J)=\sup_{a,b}\abs{\frac1{NH}
    \sum_{n\in I,h\in J} a_n b_h f(P(n)+h)},
 \qquad |a_n|,|b_h|\le1.
\end{equation}
One can choose $b_h$ to make $b_h C_h$ real and nonnegative.
We call $a$ the row weight and $b$ the column weight. There
is no bound on their total variation. In particular,
\eqref{eq:cut} allows one to test each column against the
same arithmetic sequence in the row variable.

For $H>M$ we prove $\cB_f=o(1)$ without any upper bound
on $H$ and give quantitative estimates up to $H=N^B$ for
every fixed $B$ in Section~\ref{sec:long}. In
Section~\ref{sec:maximal} we deduce Theorem~\ref{thm:opening}
in a more general form for $P(n)+h$.

\subsection{How the function matters}

We use two tests to distinguish the arithmetic of $\lambda$ from
properties shared by other completely multiplicative functions.
In the first, the function can change at very few primes.
A \emph{sign} is a function taking values in $\pmone$.

\begin{thm}\label{thm:stable}
Fix $P$ and any sequence of integers $1\le H=H(N)\le L$.
The following are equivalent.
\begin{enumerate}
\item $\log H/\log N\to d-1$.
\item For every fixed completely multiplicative sign $g$ with
$\sum_{p:\,g(p)\ne\lambda(p)}1/p<\infty$,
\[
 \max_{\substack{J\subset[1,L]\\ |J|=H}}\cB_g(P,N,J)\longrightarrow0,
\]
where the maximum is over intervals of consecutive integers.
\end{enumerate}
If the first condition fails, one can take the sum of the
reciprocals of the changed primes arbitrarily small and use
$a_n=b_h=1$ to disprove the second.
\end{thm}

For our second test we impose strong cancellation against
Dirichlet characters. For a completely multiplicative
function $g$ with $|g|\le1$ let
\[
  F_g(z,\chi)=\sum_{m\ge1} g(m)\chi(m)m^{-z},
       \qquad \Re z>1.
\]
We say that $g$ satisfies \textup{(U)} if, for every character
$\chi$ modulo $q$, this series extends holomorphically to
$\Re z>1/2$ and for all $\eta,\eps>0$ satisfies
\begin{equation}\tag{U}\label{eq:upper}
 |F_g(z,\chi)|\ll_{\eta,\eps,g}(q(2+|\Im z|))^\eps
 \qquad(\Re z\ge1/2+\eta).
\end{equation}
We use \textup{(A)} for the stronger condition that both
$F_g$ and its reciprocal are holomorphic in this half-plane
and satisfy the bound in \textup{(U)}.

\begin{thm}\label{thm:sharp}
For every $g$ satisfying \textup{(U)}, the bound
\eqref{eq:tail} holds for $g$ with just $e^{-t/2}$ on the
right and with constants allowed to depend on $g$.
There is one completely multiplicative sign $g$
satisfying even \textup{(A)} for which, for every $P$, along a
sequence $N\to\infty$ depending on $P$,
\begin{equation}\label{eq:lower}
 \max_{\substack{J\subset[1,L]\\|J|=H}}\cB_g(P,N,J)
     \gg_P\min\left(1,\frac{1+\log(L/H)}{\log N}\right)
   \qquad(1\le H\le L)
\end{equation}
simultaneously for all the indicated integer widths.
For $H\ge L N^{-1/80}$ one may take $J=[1,H]\cap\Z$,
using the same row signs and restrictions of the same column
signs for all these widths.
\end{thm}

Thus for each fixed finite $r\ge1$ the order in
\eqref{eq:moment} is attained even under \textup{(A)}, since the
$r$-norm dominates the first moment. The example uses its
freedom to choose both weights. It gives no lower bound for
$\lambda$ or for the unweighted row sum.
Theorems~\ref{thm:opening} and~\ref{thm:tail} use no
hypothesis about zeros of $L$-functions.

The distinction between the two analytic conditions matters
for $\lambda$. Its untwisted series $\zeta(2z)/\zeta(z)$
has a zero at $z=1$. In particular \textup{(A)} fails.
We give separately the consequence of assuming that
Dirichlet $L$-functions have no zeros in $\Re z>1/2$,
referred to below as Dirichlet GRH. See
Alp\"oge's announcement \cite{Alpoge} and the result
stated in \cite[Corollary~1.2]{OAI} for finite-order Hecke
characters, specialised to $\mathbb Q$. We express this
part of the argument as an implication, independently of
the verification of these recent works.

\begin{cor}\label{cor:power}
Assume Dirichlet GRH. For $f=\lambda,\mu$ the bound
\eqref{eq:tail} holds with just $e^{-t/2}$ on the right.
For every fixed $\eps>0$ and $B\ge d$, there are
$\delta,\delta'>0$ such that, uniformly for
$L N^{-\delta}\le H\le N^B$ and all row weights,
\begin{equation}\label{eq:exception}
      \#\{h\in J:C_h^*(f,a)>\eps\}\ll H N^{-\delta'}.
\end{equation}
The same holds if we sum only over primes in $I$ and divide
by their number in $I$ in the definition of $C_h^*$.
\end{cor}

This improves the count for a fixed positive bias. The
right side can still allow the same exceptional translation
at every scale.

\subsection{Related results}

Ter\"av\"ainen \cite[Theorem~2.11(ii)]{Ter} treats exactly
the family $n^d+h$ for a question about occurrence. For almost
all $h$ in logarithmic density, every value of a suitable
finite-order multiplicative function occurs at least once
along this sequence. Browning, Sofos and Ter\"av\"ainen
\cite[Theorem~1.5]{BST} obtain arbitrarily strong logarithmic
savings for the Liouville mean for almost all polynomials
in coefficient cubes of dimension at least two. Their input
length is of order $H^c$ for side length $H$ and
$0<c<5/(31d)$. Diao \cite[Theorem~1.2]{Diao} treats
binary forms with a corresponding dimension condition.
Wilson \cite[Theorem~1.1]{Wil} computes
Gaussian moments up to order $d+1$ for random polynomials
when the input length is at most a fixed power of the
logarithm of the coefficient height,
and Kravitz, Woo and Xu \cite[Theorems~1.9 and~1.10]{KWX}
obtain distributional results including sign patterns at
exponential coefficient heights. Our estimates keep every
nonconstant coefficient fixed, allow weights, and concern
the size of exceptional sets in a simultaneous range of
input lengths and translation heights. They do not give
Gaussian fluctuations.

The distinction between two orders of averaging also arises in
Frantzikinakis \cite[Theorem~2.1]{Fra}. There one first takes
correlation limits in the base variable and then a uniform
density limit in independent polynomial shifts. Here the
variables grow together. For primes there is an extensive
literature on averages with one moving coefficient. In
particular, Baier and Zhao \cite[Theorem~1]{BZ} estimate
the mean square error for primes of the form $n^2+h$,
with a singular series depending on $h$, in a range
$z^{1/2+\eps}\le H\le z/2$ at height $z$.
The mean we study has a different arithmetic function and
no singular series in the main term. Its proof nevertheless
needs to keep track of the number of roots at each prime.

\section{What two prime dilations tell us}\label{sec:idea}

We explain the argument for the square with $H=N$. Regard
$n^2+h$ as an array of integers with $N$ rows and $N$ columns.
If we add the weights of all representations of $m$, writing
\[
           u(m)=\sum_{n^2+h=m}a_n b_h ,
\]
we want to show that $\sum_m f(m)u(m)$ is small. A prime
divisor $p$ lets us move $f$ from $pm$ to $m$.
After Cauchy--Schwarz the problem involves the inner products
of $u(pm)$ and $u(qm)$ for two primes $p,q$.  This is the
principle of K\'atai's orthogonality criterion \cite{Kat}
and the argument of Bourgain, Sarnak and Ziegler \cite{BSZ}.
See \cite[Theorem~1.2 and Theorem~A]{BKLR} for the criterion
for bounded sequences and one of its generalisations.
Our $u$ may have multiple representations and need not be
bounded by one. We need a version in which an additional divisibility
condition on $m$ is free.

\subsect{Following a collision}
Take distinct odd primes $p,q$. A simultaneous representation
requires
\[
           qn^2-p\ell^2=pk-qh,\qquad 1\le h,k\le N .
\]
It follows that $\ell=\floor{\sqrt{q/p}\,n}+j$ for
$|j|\ll p+q$. For each $j$ the left hand side has a cancelling
quadratic term. Taking a difference with step $s$ and fixing
the increment $v$ of the floor gives a phase with variable part
\[
               2qs n-2pv\floor{\sqrt{q/p}\,n}.
\]
Its slope $2qs-2pv\sqrt{q/p}$ is nonzero and has a lower
bound which loses at most a fixed power of $p+q+s$.
This leads to a short list of frequencies on which the
weighted exponential sum of the original phase can be large.
Outside the list, Parseval controls both column weights. On
the list, we need only that the Fourier coefficients of $b$
be small. Section~\ref{sec:spectrum} develops this argument
in higher degree and deals with overlapping rows.

\subsect{Why we sieve first}
A large Fourier coefficient of $b$ suggests subtracting an
exponential from it. Suppose, however, that $b$ was supported
on a small exceptional set of columns. The subtraction could
spread the weight over the whole array. To keep control of
the original exceptions we first remove $fW$, where $W$
majorises the integers with no prime factor in a chosen range
$[Y,Z)$. The contribution at a fixed column $h$ is bounded
by a constant times
\[
 V(h)=\prod_{Y\le p<Z}\left(1-\frac{\#\{n\bmod p:
                                 P(n)+h\equiv0\bmod p\}}p\right).
\]
For the square and $p\nmid 2h$, the numerator is
$1+\bigl(\frac{-h}{p}\bigr)$. Thus the natural cost of a
column depends on its local roots. We use $V(h)$ both to
control the removed part and to choose the norm in which
to subtract the large frequencies. For a sparse set of
rows we improve the first estimate in mean square over $h$.
A prime dividing the denominator of a nonconstant Fourier
term of $W$ must be at least $Y$. This gives the saving
that allows us to normalise by the size of the sparse set.

The remaining function $f(1-W)$ comes with a choice of a
prime divisor. Sections~\ref{sec:sieve}--\ref{sec:diagonal}
combine the resulting dilations with the frequency estimate.
They leave a weight of bounded Fourier mass to test against
short convolutions of $f$. An increase in $Y$ reduces the
cost of the dilations while increasing the typical size
of $V(h)$ only in proportion to $\log Y$. Varying $Y$
gives the tail bound.

\subsect{Why short interval estimates need a sampling argument}
Consider a single exponential column weight. We need to
estimate sums on intervals starting at $P(n)+h_0$, with
$h_0$ common to the rows. If $H=L N^{-\delta}$, these
intervals occupy only a proportion $O(N^{-\delta})$ of the
height range. A bound for almost all origins with a
logarithmic saving in the exceptional measure may say
nothing about these intervals. In addition, the cost of our
frequency extraction is a power of $N$.

In Sections~\ref{sec:short}--\ref{sec:sample} we obtain a
power saving away from rationals of small denominator. Near
these rationals we retain a second moment over frequencies.
Most of the relevant Mellin energy can be placed on a set
of heights of small measure. We can then estimate the inner
products of the corresponding functions of $n$ and use a
short interval theorem only to bound the energy of an
individual rational twist. Section~\ref{sec:analytic} gives
a shorter alternative under \textup{(U)}.

Sections~\ref{sec:long} and~\ref{sec:maximal} treat the
large translations and assemble the ranges of $x$.
The final three sections address the stability and
sharpness questions. There the same gap $L$ governs
how often a large prime dividing one entry of the array
can also divide another.

\subsect{Conventions}
We put $e(x)=\exp(2\pi i x)$, $\T=\R/\Z$, and use
$\normT{x}$ for distance to the nearest integer.
The letters $p,q$ in products over primes and in the
dilation argument denote primes. Denominators of fractions
and moduli of characters can be arbitrary positive integers.
We write $d_b(m)$ for the number of ordered factorisations
of $m$ into $b$ positive integers. A dyadic interval of
scale $R$ will be $[R,2R)$, with endpoints truncated when
necessary. Implicit constants may depend on $P,C$ and
fixed test functions or orders of divisor functions.
For background on the first and second derivative tests
and estimates for exponential sums see \cite[Chapter~8]{IK}.
An occurrence of $N^{o(1)}$ in an upper bound is uniform
in the varying parameters in that bound.

\section{Large frequencies of the collision phase}\label{sec:spectrum}

We need to test a fixed weight against many phases. We use a
size parameter $Z\ge2$. A bound polynomial in $Z$ means a
bound $c_1 Z^{c_2}$ with fixed constants, allowed to depend
on the exponents in the hypotheses. Each such assertion
requires only $N\ge c_3 Z^{c_4}$ with the same dependencies.
Thus we may eventually take $Z$ to be a sufficiently small
fixed power of $N$.

Given $|w_n|\le1$ on $I$ and $F:I\to\Z$, consider
\[
 \cS_\eta(F,w)=\left\{\xi\in\T:
      \abs{\frac1N\sum_{n\in I}w_n e(\xi F(n))}\ge\eta\right\},
       \qquad 0<\eta\le1.
\]
We take $\eta^{-1}$ polynomial in $Z$.

\begin{lem}\label{lem:spectrum}
Let $p,q\le Z$ be distinct primes, $\alpha=(q/p)^{1/d}$,
and $1\le r<d$. Let $U,V\in\Z[x]$ have degrees at most
$r$, with the coefficient of $x^r$ in $U$ nonzero.
Assume that the coefficients of $x^i$ in both polynomials
are $O(Z^b N^{r-i})$ for a fixed $b$. For
\[
            F(n)=U(n)+V(\floor{\alpha n}),
\]
the set $\cS_\eta(F,w)$ is covered by $O(Z^{O(1)})$ arcs
of length $N^{-r}$. If $V=0$ the same holds for any fixed
$r\ge1$ without $p,q,\alpha$.
\end{lem}

\begin{proof}
Let $u,v$ be the two coefficients of degree $r$. We have
\begin{equation}\label{eq:slope}
                     |u+v\alpha^r|\gg Z^{-O(1)} .
\end{equation}
For $v\ne0$, the rational $u^d-(-v)^d(q/p)^r$ is nonzero
by the valuation at $q$, and has modulus at least $p^{-r}$.
Factor this difference and bound the other factor by a
polynomial in $Z$. When $v=0$ use $|u|\ge1$.

For $r=1$, the values of $F$ have size $O(Z^{O(1)}N)$
and multiplicity $O(Z^{O(1)})$ by \eqref{eq:slope}, since
$F(n)$ differs from a linear function of that slope by
$O(Z^{O(1)})$. Take a grid of $J_0$ equally spaced points
on $\T$, with $J_0$ of order $N$ times a sufficiently large
power of $Z$. Parseval on the grid bounds the sum of the
squared normalised exponential sums by
\[
       \frac{J_0}{N^2}\sum_m
                 \#\{n\in I:F(n)=m\}^2\ll Z^{O(1)} .
\]
Here $J_0$ is larger than the diameter of the range.
By the derivative bound $2\pi\max |F|$ we can also ensure
that the grid point nearest to any large frequency gives
modulus at least $\eta/2$. This proves the assertion.

Suppose $r\ge2$. Extend the weights by zero. The van der
Corput inequality with $K=\lceil 16\eta^{-2}\rceil$ shifts,
$K\le N$, gives some $1\le s\le K$ with
\[
 \abs{\sum_{n,n+s\in I} w_{n+s}\overline{w_n}
               e(\xi(F(n+s)-F(n)))}\gg\eta^2 N
\]
for each $\xi$ in the set. The increment of $\floor{\alpha n}$
has at most two values $l$ for each $s$.
Split accordingly and include the restriction on $n$ in
the new weight. The new polynomials are
$U(x+s)-U(x)$ and $V(x+l)-V(x)$.
The first has degree $r-1$. The coefficient hypotheses are
preserved with $r-1$ and a possibly larger exponent $b$,
by the binomial formula and the polynomial bounds on $s,l$.
For each pair $s,l$ the weight is fixed. Induction therefore
gives a cover by $O(Z^{O(1)})$ arcs of length $N^{1-r}$.

To refine this cover we claim that
\begin{equation}\label{eq:sep}
 \abs{\frac1N\sum_{n\in I} e(\theta F(n))}\le\eta^2/2
 \quad\text{if}\quad
 Z^{b_1}N^{-r}\le|\theta|\le Z^{-b_2}N^{1-r}
\end{equation}
for sufficiently large fixed $b_1,b_2$. Replacing the
floor by its argument costs $O(Z^{O(1)}|\theta|N^{r-1})$,
by the derivative bound on $V$. The same error suffices
to replace the resulting sum by the integral of
$e(\theta(U(Nx)+V(\alpha Nx)))$ on $[1,2]$.
Its modulus is
\[
       \ll_r (|\theta|N^r |u+v\alpha^r|)^{-1/r}
\]
by the integral derivative test of order $r$.
This proves \eqref{eq:sep} by \eqref{eq:slope}.

Subdivide each arc down to the upper length in \eqref{eq:sep},
then take a maximal collection of large frequencies separated
by at least the lower length. If there are $m$ such frequencies,
the corresponding exponential vectors have norm one in the
normalised inner product, and pairwise inner products of
modulus at most $\eta^2/2$. Rotate the vectors to have
positive inner products with the common test vector of norm
at most one. Cauchy--Schwarz on their sum gives
$m^2\eta^2\le m+m^2\eta^2/2$. Thus $m\le2\eta^{-2}$.
Maximality and a final subdivision into arcs of length
$N^{-r}$ prove the lemma. The proof uses only a fixed number
of descents and power inequalities in $Z$.
\end{proof}

From now until Section~\ref{sec:long} suppose $H\le M$ and set
\[
          T_0=\max(1,H/L),\qquad S=\max(H,L)=L T_0.
\]
We have $T_0\le N$ and $MT_0/(NH)=D$.
The phase needed for collisions is
\begin{equation}\label{eq:phase}
        F_j(n)=qP(n)-pP(\floor{\alpha n}+j).
\end{equation}

\begin{lem}\label{lem:refine}
For $|j|\le c_0 Z T_0$ with $c_0$ fixed and for any fixed
$B_0>0$, all but $O(T_0 Z^{-B_0})$ integers $j$ in this
range have the following property. For every $|w_n|\le1$,
$\cS_\eta(F_j,w)$ is covered by $O(Z^{O(1)})$ arcs
of length $1/S$.
\end{lem}

\begin{proof}
One differencing step as above puts us at degree $d-1$
with first leading coefficient $d q s [x^d]P\ne0$.
Since $|j|\ll ZN$, the lower coefficients satisfy the
scale bounds of Lemma~\ref{lem:spectrum}. We therefore
have the conclusion with $1/L$ in place of $1/S$ for
\emph{all} $j$.

Take a sufficiently large fixed $B_1>B_0$.
If $T_0\le Z^{2B_1}$, subdivide this cover. Otherwise
discard the $|j|<T_0 Z^{-B_1}$, at the stated cost.
For the remaining $j$, the polynomial
\[
                     G_j(x)=qP(x)-pP(\alpha x+j)
\]
has degree $d-1$. Indeed the degree $d$ terms cancel, and
its next coefficient is
\[
 (q-p\alpha^{d-1})[x^{d-1}]P
                  -d p\alpha^{d-1} j [x^d]P .
\]
The term involving $j$ dominates since $|j|>Z^{B_1}$
and $B_1$ can be chosen large enough in terms of $P,d$.
Thus the leading coefficient of $G_j(Nx)$ has modulus
$\gg Z^{-O(1)}S$, and all its coefficients are
$O(Z^{O(1)} S)$ by $|j|\ll ZT_0$ and $T_0\le N$.

In the unweighted sum with phase $\theta F_j(n)$ the
replacement by $\theta G_j(n)$ costs
$O(Z^{O(1)}|\theta| L)$. The Riemann sum costs
$O(Z^{O(1)}|\theta| S/N)$, covered by the same bound.
The integral derivative test in degree $d-1$ (direct
integration in degree one) now gives the analogue of
\eqref{eq:sep} on
\[
                Z^{b_1}/S\le|\theta|\le Z^{-b_2}/L .
\]
Apply the same separation argument inside the arcs already
found at scale $1/L$. If this range is empty, the ratio
$S/L$ is polynomial in $Z$ and subdivision alone suffices.
\end{proof}

\section{A sieve depending on the column}\label{sec:sieve}

Choose a fixed dyadic $Y_0$ larger than $2d$ and than all
prime factors of the leading coefficient of $P$. Take powers
of two $Y,Z$ with
\begin{equation}\label{eq:sievechoice}
             \max(Y_0,D)\le Y\le Z/2,\qquad Z\le N^c .
\end{equation}
We will decrease $c>0$ a finite number of times, always
independently of the desired logarithmic saving in
\eqref{eq:tail}. In particular $H\ge L/Z$.
Put $\cP=\{p:Y\le p<Z\}$ and
\[
  \rho_h(p)=\#\{u\bmod p:P(u)+h\equiv0\bmod p\},\quad
  V(h)=\prod_{p\in\cP}(1-\rho_h(p)/p),\quad
  \beta_0=\frac{\log Y}{\log Z}.
\]
We have $0\le \rho_h(p)\le d$, even with repeated roots, and
its mean on $h\bmod p$ is one. Mertens' estimates give
$V(h)\gg_d\beta_0^d$.

\subsect{A product of upper bounds}
Split $\cP$ into the bands
\[
  \cP_j=\cP\cap[Z^{2^{-j-1}},Z^{2^{-j}}),\qquad j\ge0.
\]
Write $\omega(m)$ for the number of distinct prime factors
of $m$. Let
\begin{equation}\label{eq:wdef}
 w_j(m)=
 \sum_{\substack{s\mid m,\ \omega(s)\le2j+2\\
              p\mid s\Rightarrow p\in\cP_j}}\mu(s),
 \qquad W(m)=\prod_{j\ge0}w_j(m),\qquad
 W_{<j}(m)=\prod_{i<j} w_i(m).
\end{equation}
We can omit empty bands. For $k>0$ distinct prime divisors
of $m$ in band $j$, the truncated alternating sum is
$\binom{k-1}{2j+2}$, and for $k=0$ it is one.
In particular $W$ is a nonnegative majorant of the indicator
that none of the primes divides $m$. Its expansion
$W(m)=\sum_{s\mid m}c_s$ has $c_1=1$ and nonzero coefficients
$c_s=\mu(s)$ supported on squarefree $s\le Z^8$, since
$\sum_{j\ge0}(2j+2)2^{-j}=8$.

\begin{lem}\label{lem:bonf}
For $0\le g(p)\le d/p$ on $\cP$,
\begin{equation}\label{eq:sievemean}
  \prod_{p\in\cP}(1-g(p))
   \le \sum_s c_s\prod_{p\mid s}g(p)
   \ll_d\prod_{p\in\cP}(1-g(p)).
\end{equation}
The same holds for any subcollection of bands, with the
corresponding coefficients and set of primes.
\end{lem}

\begin{proof}
Choose divisors independently with probabilities $g(p)$.
In each band the expectation of the majorant exceeds
the probability of no divisor by at most
\[
             \frac{(\sum_{p\in\cP_j} g(p))^{2j+3}}{(2j+3)!},
\]
by the next Bonferroni inequality. Each sum in the numerator
is $O_d(1)$ by Mertens' estimates, and the band product
$\prod_{p\in\cP_j}(1-g(p))$ is bounded below in terms of $d$,
since $g(p)\le1/2$. The relative errors are summable over $j$.
\end{proof}

\begin{lem}\label{lem:column}
We have
\begin{align}
  \frac1N\sum_{n\in I}W(P(n)+h)&\ll V(h)\qquad(h\in J),
       \label{eq:column}\\
                 \E_{h\in J} V(h)&\ll \beta_0,
       \label{eq:Vmean}
\end{align}
provided $c$ in \eqref{eq:sievechoice} is sufficiently small.
\end{lem}

\begin{proof}
For \eqref{eq:column}, count roots in $n$ modulo $s$.
The density is $\prod_{p\mid s}\rho_h(p)/p$ by the Chinese
remainder theorem, and the number of roots is at most $s$.
The total error in the normalised mean is $O(Z^{16}/N)$.
Apply \eqref{eq:sievemean} and $V(h)\gg_d(\log Z)^{-d}$.

For \eqref{eq:Vmean} bound $V(h)$ above by the middle
expression in \eqref{eq:sievemean} with $g(p)=\rho_h(p)/p$.
The factor indexed by $s$ has average $1/s$ on a period
of length $s$ in $h$. The total error from incomplete periods
is $O(Z^{16}/H)$. Apply \eqref{eq:sievemean} again with
$g(p)=1/p$ and use Mertens' product formula.
\end{proof}

\subsect{A variance bound for sparse rows}
If we only use $w_n\le1$ in \eqref{eq:column}, then we lose
the density of a sparse set of rows. We retain it by allowing
an exceptional set of columns. Recall the additive large
sieve for a trigonometric polynomial $B$ whose frequencies
are in an interval of length $K$. At $\delta$-separated
points $\xi$ on $\T$ we have
\begin{equation}\label{eq:largesieve}
             \sum_\xi |B(\xi)|^2
                      \ll (K+\delta^{-1})\int_\T |B|^2 .
\end{equation}
Translate the indices to $[0,K]$ by modulation. Bound each
squared value by the mean on the interval of length $\delta$
centred at that point plus the integral of $|(|B|^2)'|$
there. Sum over the disjoint intervals and use Cauchy--Schwarz
and $\|B'\|_2\le2\pi K\|B\|_2$. We also use the dual
inequality, which follows by taking the adjoint matrix.

\begin{lem}\label{lem:sparse}
For $0\le w_n\le1$, $\sum_{n\in I} w_n\le\sigma N$,
$0<\sigma\le1$, let
\[
             B(h)=\frac1N\sum_{n\in I}w_n W(P(n)+h).
\]
There is a $B_0$ with $0\le B_0\ll_d\sigma\beta_0$ such that
\begin{equation}\label{eq:sparse}
               \E_{h\in J}|B(h)-B_0|^2\ll_d\sigma\beta_0^2/Y.
\end{equation}
Consequently $B(h)\ll_d\sigma\beta_0$ except on a proportion
$O_d(1/(\sigma Y))$ of columns. This also holds for $H>M$.
\end{lem}

\begin{proof}
Expand each divisibility condition and gather reduced fractions,
\[
 W(m)=\sum_{r\le Z^8} b_r \sum_{a\bmod r}^{*} e(am/r),
 \qquad b_r=\sum_{s:\ r\mid s}\frac{c_s}s ,
\]
where the star restricts to units, including the zero class
for $r=1$. The support consists of squarefree $r$ composed
of primes of $\cP$, and $b_1\ll\beta_0$ by
\eqref{eq:sievemean}. Take $B_0=b_1 N^{-1}\sum_n w_n$.
More generally, for an absolute $K_2$,
\begin{equation}\label{eq:br}
                        |b_r|\ll\beta_0 K_2^{\omega(r)}/r.
\end{equation}
Indeed, on bands containing no prime of $r$ keep the signs
and use \eqref{eq:sievemean} for their product with $g(p)=1/p$.
On each remaining band extract the reciprocals of the
primes forced by $r\mid s$ and bound the rest absolutely
by $\prod_{p\in\cP_j}(1+1/p)$. Its ratio to
$\prod_{p\in\cP_j}(1-1/p)$ is bounded by an absolute
constant since the sum of reciprocals in the band is bounded.

The reduced fractions are $Z^{-16}$-separated, and
$H\ge L/Z\gg Z^{16}$. By duality in \eqref{eq:largesieve}
the variance about $B_0$ is at most a constant times
\[
    \sum_{r>1}|b_r|^2\sum_{a\bmod r}
                 \abs{\frac1N\sum_n w_n e(aP(n)/r)}^2.
\]
For each admissible $r$, the inner sum is
\[
     \frac r{N^2}\sum_{\substack{n,\ell\in I\\
               P(n)\equiv P(\ell)\bmod r}} w_n w_\ell
                    \ll \sigma d^{\omega(r)} .
\]
For each $n$ there are at most $d^{\omega(r)}$ classes
of $\ell$, and $r<N$. By \eqref{eq:br} the total is
\[
 \ll\sigma\beta_0^2
       \left(\prod_{p\in\cP}(1+dK_2^2/p^2)-1\right)
 \ll_d\sigma\beta_0^2/Y .
\]
The assertion on the exceptional proportion follows by
Chebyshev's inequality.
\end{proof}

\subsect{A norm adapted to the roots}
To use \eqref{eq:column} we will need control of
$\sum_h V(h)|b'_h|^2$ after extracting frequencies from
$b$. The dual vectors for the exact weight $V$ involve
its reciprocal, which can have a very long period.
The next approximation keeps the cost of a projection
polynomial in $Z$.

\begin{lem}\label{lem:reciprocal}
There is a positive function $U$ on $\Z$ such that
\[
 \frac1{2V(h)}\le U(h)\le\frac1{V(h)},\qquad
 U(h)=\sum_\gamma u_\gamma e(\gamma h),
 \qquad \sum_\gamma |u_\gamma|\ll_d Z^{O_d(1)}
\]
with a finite sum.
\end{lem}

\begin{proof}
Expand $1/V(h)=\prod_{p\in\cP}(1+\rho_h(p)/(p-\rho_h(p)))$
and retain products indexed by $s\le Z^{b_0}$.
After division by $1/V(h)$, the terms are probabilities
for the product $s$ of independently selected primes with
selection probabilities $\rho_h(p)/p$. Since
$\E\log s\le d\sum_{p<Z}(\log p)/p\ll d\log Z$,
Markov's inequality gives the lower bound for sufficiently
large fixed $b_0$. Each retained term is bounded by one and
periodic in $h$ modulo $s$. Its Fourier expansion costs at
most $s$ in the sum of absolute coefficients.
\end{proof}

\section{Removing large frequencies from a weight}\label{sec:projection}

We want small Fourier coefficients on the entire circle to
handle divisibility conditions. For the part removed it will
be convenient instead to work on the orthogonal grid
$\cG=H^{-1}\Z/\Z$.

\begin{lem}\label{lem:projection}
For each fixed $A_0>0$ there is $K_1\ge1$ such that, if $c$
in \eqref{eq:sievechoice} is sufficiently small, each column
weight $b$ has a decomposition $b=b'+v$ on $J$ with
\begin{align}
  \frac1H\sum_{h\in J} V(h)|b'_h|^2&\ll\beta_0,
        \label{eq:benergy}\\
 v_h=\sum_{\xi\in\cG} z_\xi e(\xi h),\qquad
 \sum_\xi |z_\xi|&\ll Z^{K_1}\log N,\qquad
 \sum_\xi |z_\xi|^2\ll(\log N)^d.       \label{eq:vnorm}
\end{align}
Moreover, put
\[
             u(m)=\sum_{\substack{n\in I,\ h\in J\\
                         P(n)+h=m}} a_n b'_h.
\]
For every row weight $a$, distinct primes $p,q\in\cP$
and every positive integer $r$,
\begin{equation}\label{eq:cross}
     \abs{\sum_{m:\ r\mid m} u(pm)\overline{u(qm)}}
        \ll T_0 NH Z^{-A_0}.
\end{equation}
\end{lem}

\begin{proof}
Use the inner product with norm
$\|w\|_*^2=H^{-1}\sum_{h\in J}|w_h|^2/U(h)$,
where $U$ is from Lemma~\ref{lem:reciprocal}.
The initial squared norm is $O(\beta_0)$ by
\eqref{eq:Vmean}. Fix $\delta_0=Z^{-B_2}$ with $B_2$ to
be selected. Whenever the current vector $w$ has
$|H^{-1}\sum_h w_h e(-\xi h)|>\delta_0$ for some $\xi\in\T$,
subtract its orthogonal projection on $U(h)e(\xi h)$.
The inner product with that vector is exactly the correlation
just tested. If the projection coefficient is $z$, the energy
drops by at least $\delta_0 |z|$ and by at least
$\delta_0^2/(H^{-1}\sum_h U(h))$. The process stops after
finitely many steps. The residual $b'$ satisfies
\eqref{eq:benergy} and
\begin{equation}\label{eq:bfourier}
 B(\xi)=\sum_{h\in J} b'_h e(\xi h),\qquad
 \sup_{\xi\in\T}|B(\xi)|\le\delta_0 H,\qquad
 \sum_{h\in J}|b'_h|^2\ll H(\log Z)^d.
\end{equation}
The last inequality follows from the lower bound on $V$
and is independent of $B_2$.

The sum of the moduli of the projection coefficients is
$O(1/\delta_0)$. Lemma~\ref{lem:reciprocal} expresses the
part removed as a sum of exponentials costing $O(Z^{K_1})$
in absolute coefficients. Expanding one such exponential
on $\cG$ costs $O(\log(2H))$ by the geometric sum formula.
This gives the first bound of \eqref{eq:vnorm}. The second
follows by Parseval from $v=b-b'$ and \eqref{eq:bfourier}.

\subsect{Adding a congruence}
In the product in \eqref{eq:cross}, simultaneous
representations satisfy
\begin{equation}\label{eq:collision}
                 qP(n)-pP(\ell)=pk-qh
       \qquad(n,\ell\in I,\ h,k\in J).
\end{equation}
Since $(p,q)=1$, this equality is sufficient to give an
integer $m$ with $P(n)+h=pm$, $P(\ell)+k=qm$.
Now $r\mid m$ is equivalent to $pr\mid P(n)+h$.
Expand the latter indicator as the average of
$e(\gamma(P(n)+h))$ over $\gamma\in (pr)^{-1}\Z/\Z$.
We will have a uniform bound for each $\gamma$, so that
no size restriction on $r$ is required.

The right side of \eqref{eq:collision} has modulus at most
$2CZ S$. By looking at terms of degree $d$ we obtain
$|\ell^d-(\alpha n)^d|\ll Z S$ for $\alpha=(q/p)^{1/d}$.
Since $\ell>N$ and $\alpha n>0$, this implies
$\ell=\floor{\alpha n}+j$ with $|j|\ll ZT_0$.
Put in the weight $w_n=a_n\overline{a_\ell}e(\gamma P(n))$
the conditions $\ell\in I$ and $|F_j(n)|\le2CZ S$,
setting it to zero elsewhere. Choose a power of two
$Q\asymp_C ZS$ with $Q>4CZ S$.
On these supports \eqref{eq:collision} is equivalent to the
congruence modulo $Q$. For fixed $j,\gamma$ its contribution is
\begin{equation}\label{eq:crossgrid}
 \frac1Q\sum_{k'\bmod Q}
  \left(\sum_{n\in I} w_n e(k' F_j(n)/Q)\right)
      B(qk'/Q+\gamma)\overline{B(pk'/Q)} .
\end{equation}

\subsect{Choosing the cutoffs}
As $p,q$ are odd and $H<Q$, the mean square of either
$B$ factor on this grid equals $\sum_h|b'_h|^2$.
Thus each $j$ costs $O(NH(\log Z)^d)$ by Cauchy--Schwarz.
With $\eta=Z^{-A_0-d-5}$, the terms with inner sum of modulus
less than $\eta N$ cost at most this bound times $\eta$.
Sum over the $O(ZT_0)$ choices of $j$. For the other terms
discard the exceptional $j$ in Lemma~\ref{lem:refine}
using $B_0=A_0+d+5$ and the full bound per $j$.

For each remaining $j$ there are only $O(Z^{b_3})$
grid points to consider, since an arc of length $1/S$
meets $O_C(Z)$ of them. Here $b_3$ was fixed independently
of $B_2$. Each point costs at most $N\delta_0^2 H^2/Q$.
Summing and using $H\le S$ proves \eqref{eq:cross} on
taking $2B_2>b_3+A_0+3$. This fixes $K_1$, and the
power conditions in Section~\ref{sec:spectrum} can all
be met by decreasing $c$.
\end{proof}

\section{Paying for a selected divisor}\label{sec:diagonal}

We now split the function, using Lemma~\ref{lem:sparse} on
$fW$ directly. We only apply Lemma~\ref{lem:projection}
to weights testing $f(1-W)$.

\begin{prop}\label{prop:reduction}
Suppose $f=\mu$ or $f$ is completely multiplicative and
bounded in modulus by one. Put $g=f(1-W)$. With
$A_0=32$ and $v$ as in Lemma~\ref{lem:projection},
\begin{equation}\label{eq:reduce}
 \frac1H\sum_{h\in J}|C_h(g,a)|
 \ll \frac{\sqrt{D\log Y/Y}}{\log Z}
       +\sup_v\abs{\frac1{NH}
                  \sum_{n\in I,h\in J} a_n v_h g(P(n)+h)} .
\end{equation}
The supremum may be taken over the vectors satisfying
\eqref{eq:vnorm} with the constants of that lemma.
\end{prop}

\begin{proof}
Choose the column phases attaining the sum of moduli and
write $b=b'+v$. We need only estimate $\sum_m g(m)u(m)$.

\subsect{Selecting a prime}
Telescope the product in \eqref{eq:wdef}. In the expansion
of $1-w_j(m)$ choose the smallest prime of each nonempty
subset. This gives
\begin{align}
 1-W(m)&=\sum_{j\ge0}W_{<j}(m)
             \sum_{\substack{p\in\cP_j\\p\mid m}} U_p(m/p),
                   \label{eq:telescope}\\
 U_p(v)&=\sum_{\substack{s\mid v,\ \omega(s)\le2j+1\\
       \ell\mid s\Rightarrow \ell\in\cP_j,\ \ell>p}}\mu(s).
                   \label{eq:primeweight}
\end{align}
Here $\ell$ ranges over primes and the sign uses
$-\mu(ps)=\mu(s)$ for $(p,s)=1$. All divisor indices are
at most $Z^8$. In particular $U_p(pm)=U_p(m)$, and
$W_{<j}(pm)=W_{<j}(m)$.

On a nonempty piece $\cP_j\cap[R,2R)$ with $R$ dyadic,
the corresponding sum is
\begin{equation}\label{eq:piece}
 \sum_{m\le c_2 M/R} W_{<j}(m) f(m)
      \sum_p f(p)U_p(m)u(pm)\iota_p(m),
\end{equation}
where $\iota_p(m)=\ind_{p\nmid m}$ for $f=\mu$ and
$\iota_p(m)=1$ otherwise. We have taken $c_2$ large enough
to cover the support of every $u(pm)$ in this piece.

\subsect{The two factors}
Apply Cauchy--Schwarz in $m$ with the nonnegative weight
$W_{<j}(m)$. The square of the first factor is at most
\begin{equation}\label{eq:factorone}
 \sum_{m\le c_2 M/R} W_{<j}(m)
       \ll \frac M R\frac{\log(2R)}{\log Z}.
\end{equation}
In fact the upper endpoint of the band $\cP_j$ before
truncation is at most $(2R)^2$. Count multiples of each
divisor, use \eqref{eq:sievemean} with $g(p)=1/p$, and
apply Mertens' estimates. The error $O(Z^8)$ is absorbed.

In the second factor squared, the terms with distinct primes
$p,q$ contribute $O(T_0 NH Z^{-3})$ in total.
Expand $W_{<j}, U_p,U_q$ and the two factors $\iota$.
There are at most $4 Z^{26}$ terms including the choices
of $p,q$. Each term leaves one condition of divisibility by
a least common multiple. We may drop the upper bound on $m$
inside these sums by the support of $u(pm)$. Apply
\eqref{eq:cross}.

For the diagonal, the spacing of $P(n)$ gives at most
$O_P(T_0)$ representations of each $m$. Cauchy--Schwarz
on each set of representations bounds the diagonal by a
constant times
\begin{equation}\label{eq:diagonal}
 T_0\sum_{h\in J}|b'_h|^2
  \sum_p\sum_{n\in I}\ind_{p\mid P(n)+h} W_{<j}(P(n)+h)
                                      |U_p(P(n)+h)|^2 .
\end{equation}
For fixed $h,p$, the primes of $W_{<j}$ are disjoint from
those of $U_p$, and both sets avoid $p$. In the square of
$U_p$ we may take absolute values of the divisor coefficients.
The sum of the resulting densities is at most
\[
           \prod_{\ell\in\cP_j,\ \ell>p}(1+3d/\ell)\ll_d1.
\]
Indeed a prime in the least common multiple can occur on
the first side, the second, or both. Its density of roots
is at most $d/\ell$ in all three cases.

Retain the signs in $W_{<j}$ and apply \eqref{eq:sievemean}.
There are at most $Z^{24}$ terms with moduli at most $Z^{25}$.
Counting roots modulo these moduli therefore costs at most
$O(Z^{49})$ in boundary errors. If $\rho_h(p)=0$ the sum
vanishes, and otherwise $N/p$ times the product of local
densities of avoidance dominates this error for small $c$.
Hence the inner sum over $n$ in \eqref{eq:diagonal} is
\[
 \ll N\frac{\rho_h(p)}p\prod_{i<j}\prod_{\ell\in\cP_i}
          (1-\rho_h(\ell)/\ell)
 \ll_d N\frac{\rho_h(p)}p V(h)
                   \left(\frac{\log(2R)}{\log Y}\right)^d.
\]
The last comparison uses
$(1-d/\ell)^{-1}\le(1-1/\ell)^{-d}\exp(O_d(1/\ell^2))$
and the upper endpoint bound on band $j$.

The sum of $\rho_h(p)/p$ over the dyadic piece is
$O_d(1/\log(2R))$ by the prime counting bound. Now
\eqref{eq:benergy} bounds the entire second factor squared,
including the off-diagonal error, by
\begin{equation}\label{eq:factortwo}
     \ll T_0 NH \frac{\beta_0}{\log(2R)}
      \left(\frac{\log(2R)}{\log Y}\right)^d .
\end{equation}
This is where using the same $V(h)$ in the projection
and the sieve preserves the size of the initial energy.

\subsect{Summing the pieces}
Multiply \eqref{eq:factorone} and \eqref{eq:factortwo},
take the square root and divide by $NH$. Since $MT_0/(NH)=D$,
the result is
\[
       \ll\frac{\sqrt{D\log Y/R}}{\log Z}
                 \left(\frac{\log(2R)}{\log Y}\right)^{d/2}.
\]
Each dyadic interval of primes meets at most two nonempty
bands. On setting $R=2^kY$, the factor $2^{-k/2}$ absorbs
the polynomial loss in $1+k$. This proves \eqref{eq:reduce}.
\end{proof}

We give the last step of the tail estimate now, to specify
the precision needed from the analytic argument.

\begin{lem}\label{lem:last}
Suppose $Z\asymp N^c$ with $c>0$ fixed sufficiently small.
If the supremum in \eqref{eq:reduce} is
$O_A((\log N)^{-A})$ for all $A>0$, uniformly in the choices
in \eqref{eq:sievechoice}, then \eqref{eq:tail} and
\eqref{eq:moment} hold. If the supremum is $O(N^{-\gamma})$
with $\gamma>0$ and $c\le\gamma$, then \eqref{eq:tail}
holds without the term $(\log N)^{-A}$.
\end{lem}

\begin{proof}
We first omit the maximum in $C_h^*$.
Take $Y$ dyadic in
$[Y_0D\sigma^{-2}\exp(t),2Y_0D\sigma^{-2}\exp(t))$.
If $Y>Z/2$ we may take the threshold in \eqref{eq:tail}
at least one by choosing $C_*$ large enough, independently
of $A$. Otherwise apply Lemma~\ref{lem:sparse} with
$w_n=|a_n|$. The contribution of $fW$ is
$O(\sigma\log Y/\log N)$ except on a proportion
$O(1/(\sigma Y))$. Markov's inequality at the threshold
$\sigma\log Y/\log N$ in \eqref{eq:reduce} gives an
exceptional proportion
\[
      \ll \frac1{\sigma}\sqrt{\frac{D}{Y\log Y}}+
               O_A(\sigma^{-1}(\log N)^{-A}),
\]
using exponent $A+1$ for the supremum. The first term
is $O(e^{-t/2})$. In the power-saving case the other error
is $O(\sigma^{-1}N^{-\gamma}\log N)$. We have
$\sigma^{-1}\exp(t/2)\ll \sqrt Z$, so this is also
$O(e^{-t/2})$.

\subsect{Maximising without a logarithmic loss}
Place intervals of lengths $|a_n|$ in order on a segment
of length $\sigma N$, marking each by $a_n/|a_n|$ and
omitting zero terms. Give the unused part weight zero.
Every portion of the segment gives row coefficients by
multiplying the length of overlap with each marked interval
by its mark. They have modulus at most one.

At level $j$ divide the segment into $2^j$ equal parts.
Apply the bound just proved to each part with mass parameter
$\sigma 2^{-j}$ and tail parameter $t+4j$.
Take the union up to $j_0=\lceil 2\log_2\log N\rceil$.
The total exceptional proportion is at most
\[
 \ll\sum_{j=0}^{j_0}2^j e^{-t/2-2j}
    +O_A\left(\sigma^{-1}(\log N)^{-A-4}
                                 \sum_{j=0}^{j_0}4^j\right)
 \ll_A e^{-t/2}+\sigma^{-1}(\log N)^{-A}.
\]
In the power-saving case only the first sum occurs.
Every initial segment is a union of at most one such
part at each level and a remainder of length at most
$\sigma N 2^{-j_0}$. Off the exceptional set, after
division by $\sigma N$ the sum of the bounds is at most
\[
       \ll \sum_{j\ge0}2^{-j}
            \frac{1+\log(D/\sigma)+t+5j}{\log N}
           +2^{-j_0}.
\]
Taking differences of two initial segments proves
\eqref{eq:tail} with an adjusted $C_*$. Finally integrate the
tail using $C_h^*/\sigma\le1$ and $A>r+B+1$ for
$\sigma\ge(\log N)^{-B}$. This gives the stated moment
bounds, including \eqref{eq:moment} for $\sigma=1$.
\end{proof}

\section{Short convolutions and the frequency split}\label{sec:short}

We return to $f=\lambda,\mu$. In $f(1-W)$ the selected
divisors are short compared with the height $M$. We will
allow any convolution
\begin{equation}\label{eq:short}
       F=f*\nu,\qquad
       \nu(k)=0\ \ (k>N^{0.002}),\qquad |\nu(k)|\le d_b(k),
\end{equation}
where $*$ denotes Dirichlet convolution and $b$ is a fixed
positive integer. For example $F=f$ is allowed. We use
$|F(m)|\le d_{b+1}(m)$, and on $m\ll M$ this is $N^{o(1)}$.
The inequalities
\[
  \sum_{m\le X}\frac{d_b(m)}m\ll_b(\log(2X))^b,\qquad
  d_b(m)^2\le d_{b^2}(m)
\]
follow by counting factorisations. For the second, on each
prime power assign to two distributions of the exponent a
nonnegative integer matrix with those row and column sums.

Here is the analytic result needed by Lemma~\ref{lem:last}.

\begin{prop}\label{prop:test}
For every fixed $K_1\ge1$ there is $c_1>0$ such that for
$c\le c_1$, $Z\le N^c$ and $D\le N^c$, every $v$ as in
\eqref{eq:vnorm} satisfies, for all $A>0$,
\begin{equation}\label{eq:test}
   \frac1{NH}\abs{\sum_{n\in I,h\in J}a_n v_h F(P(n)+h)}
         \ll_{A,b,K_1} (\log N)^{-A}.
\end{equation}
The same bound holds for $v_h=e(\xi h)$ for any real $\xi$.
\end{prop}

The last assertion already gives cancellation on average
over $n$ of the absolute values of individual twisted short
sums at lengths $L N^{-c_1}$. In the proof it follows
also from \eqref{eq:vnorm} by expanding on $\cG$.

\subsect{From the proposition to the theorem}
First take $Z\asymp N^c$ with $8c\le0.001$.
For $\lambda$, we have $f(1-W)=f*\nu$ with
$\nu(s)=-c_s f(s)$ for $s>1$ and $\nu(1)=0$.
For $\mu$ and squarefree $s$ use the identity
\begin{equation}\label{eq:gcd}
       \mu(sv)=\mu(s)\sum_{\substack{r\mid v\\r\mid s^\infty}}\mu(v/r).
\end{equation}
Here $r\mid s^\infty$ means that every prime dividing $r$
divides $s$. For each prime dividing both $s$ and $v$, the
two nonzero local terms cancel. Keeping $r\le N^{0.001}$
gives a convolution \eqref{eq:short} with $k=sr$ and
coefficient of modulus at most one, since $s=\rad(k)$.
The omitted part has sum of absolute values over $m\ll M$
at most
\[
   \ll M\sum_{s\le Z^8}\frac1s
       \sum_{\substack{r>N^{0.001}\\r\mid s^\infty}}\frac1r
   \ll M N^{-0.0005+o(1)} .
\]
Indeed $\prod_{p\mid s}(1-p^{-1/2})^{-1}\ll_\eps s^\eps$
for each $\eps>0$, by comparing each factor for large $p$
with $p^\eps$. The normalised cost on the array with weight
$v$ is $O(D Z^{K_1} N^{-0.0005+o(1)})$ by multiplicity.
We fix the collision exponent $A_0=32$ and hence $K_1$
first. We then choose $c$ small enough for the spectral
and sieve arguments, for $c\le c_1$ in the proposition,
and for $8c\le0.001$ and $c(K_1+1)<0.00025$.
This gives a power saving independent of $A$. Proposition~\ref{prop:test} and Lemma~\ref{lem:last}
therefore give Theorem~\ref{thm:tail}.

\subsect{Two tasks}
To prove the proposition, we need a little room below
the length $L$ for a Mellin inversion and still more room
between the denominators and the inversion height.
For definiteness set
\begin{equation}\label{eq:par}
  \tau=10^{-10},\quad \theta=\tau/50,\quad
  H'=\min(H,L),\quad
  \cR=\{a/q\bmod1:(a,q)=1,\ 1\le q\le N^\theta\}.
\end{equation}
The small numerical exponents here and in \eqref{eq:short}
are chosen for slack. Call $\xi\in\T$ major if
$\normT{\xi-\alpha}\le N^\theta/H'$ for some
$\alpha\in\cR$, and minor otherwise. For $c\le\theta$
the arcs are disjoint, since distinct fractions are
separated by at least $N^{-2\theta}$.

We will obtain a power saving for each minor frequency,
which pays for the first bound of \eqref{eq:vnorm}.
For the major frequencies we will use the second bound
of \eqref{eq:vnorm}, keeping distinct rational centres
together in a quadratic estimate.

\section{A power saving off the major arcs}\label{sec:minor}

\begin{lem}\label{lem:minor}
There are $\gamma,c_2>0$ such that if $D\le N^{c_2}$ and
$\xi$ is minor, then
\[
  \frac1{NH}\abs{\sum_{n\in I,h\in J}
              a_n e(\xi h)F(P(n)+h)}\ll N^{-\gamma}.
\]
\end{lem}

\begin{proof}
Partition $J$ into intervals $J_1$ of lengths $H_1$ between
$H'/3$ and $H'$. The arguments have size comparable with $M$,
and on each resulting array their multiplicity is bounded.
We will prove the estimate with $H_1,J_1$ in place of $H,J$.

\subsect{A convolution identity}
Use $\lambda(m)=\sum_{s^2\mid m}\mu(m/s^2)$, keeping only
$s=1$ when $f=\mu$. Discarding $s>N^{1/100}$ costs
$O(M N^{-1/100+o(1)})$ before normalisation, by counting
multiples of $ks^2$ and summing $d_b(k)/k$.
The ratio $M/(NH_1)\ll D$ is harmless for sufficiently
small $c_2$.

Let $R_0=\lceil(C_0M)^{1/3}\rceil$, where $C_0$ exceeds
the largest normalised height. We use the threefold case
of the convolution method of Heath-Brown \cite{HBid},
here applied to $\mu$,
\begin{equation}\label{eq:HB}
  \mu=\sum_{j=1}^3(-1)^{j-1}\binom3j
         \mu_{\le R_0}^{*j}*\one^{*(j-1)}
              \quad\text{on }[1,C_0M].
\end{equation}
Here $\one$ is the constant function one, the subscript
restricts support, and a zeroth convolution power is
$\delta_1$. Indeed $\delta_1-\one*\mu_{\le R_0}$ vanishes
up to $R_0$. Cube it under convolution, convolve with $\mu$
and expand. The identity gives up to three variables with
M\"obius coefficients and up to two free variables with
coefficient one.

\subsect{Only small M\"obius variables}
Split every M\"obius variable at $N^{1/100}$.
When they are all small, their product with $ks^2$ is
at most $N^{0.052}$. Its coefficient is bounded by a fixed
divisor function. At least one free variable is necessary.

We use Matom\"aki, Shao, Tao and Ter\"av\"ainen
\cite[Definition~4.1 and Theorem~4.2(i),(iv)]{MSTT}.
For clarity, the following is the specialisation we need.
Write $X$ for the starting point of the interval of
length $H_1$ on a row, so $X\asymp M$ and $2\le H_1\le X$.
Take $\delta=N^{-\sigma}<1/\log X$ with $\sigma>0$
fixed and small. The coefficient $\alpha_0$ supported up
to $U_0=N^{0.052}$ satisfies
$\sum_{m\le U}|\alpha_0(m)|^2\le U/\delta$ for every
$U\ge1$ by the divisor bound. The free functions $\one$
satisfy the required variation bound with modulus one.
For the circle with degree one filtration use the mean-zero
Lipschitz function $e(x)$ and the polynomial orbit $m\xi$.
The complexity and Lipschitz bounds are then fixed.
The maximal sum in the cited theorem includes our whole
interval. If the twisted sum of $\alpha_0*\one$ or
$\alpha_0*\one*\one$ has modulus at least $\delta H_1$,
we must have either
\[
  H_1\ll \delta^{-O(1)}(U_0+X^{1/3}U_0^{2/3})
\]
or some $1\le l\ll\delta^{-O(1)}$ with
$\normT{l\xi}\ll\delta^{-O(1)}/H_1$.
Indeed a nontrivial horizontal character on this circle
is multiplication by a nonzero integer, and the degree
one smoothness norm controls $H_1\normT{l\xi}$.
The length alternative is impossible for sufficiently
small $\sigma,c_2$, since $H_1\gg N^{d-1-c_2}$ and $d\ge2$.
Taking $\sigma$ small in terms of $\theta$ also rules out
the rational alternative by the definition of minor arcs.
This gives a power saving on each row.

\subsect{An intermediate variable}
Otherwise isolate the first M\"obius variable larger than
$N^{1/100}$ in a fixed ordering, and split it into dyadic
pieces of scale $U$. Then
\[
        N^{1/100}/2\le U\ll M^{1/3}\ll L N^{-1/4}.
\]
Group the other variables together. Up to fixed coefficients
we have a sum
\[
   \sum_{u\asymp U}\alpha_u
      \sum_{v\asymp V_0}\beta_v G(uv)e(\xi uv),
 \qquad V_0=M/U,\qquad
 G(m)=\sum_{n\in I}a_n e(-\xi P(n))\ind_{m-P(n)\in J_1}.
\]
The ranges of $v$ can be enlarged to a common interval
because $G$ imposes the height constraint.
The coefficients are $O(N^{o(1)})$.
The spacing gives $|G|\ll1$ and the total variation of $G$
is $O(N)$ since each row contributes a single weighted
interval. We are using one frequency for all rows.

Apply Cauchy--Schwarz in $v$ and expand. For $u\ne u'$
the sum in $v$ is
$O(\min(V_0,N/\normT{\xi(u-u')}))$ by partial summation,
with the trivial bound when the denominator vanishes.
The square of the original sum divided by $M^2$ is thus
at most
\begin{equation}\label{eq:spacing}
 \ll N^{o(1)}
  \left(\frac1U+\frac1U\sum_{1\le r\le 2U}
        \min\left(1,\frac{U}{L\normT{\xi r}}\right)\right).
\end{equation}
Take a reduced Dirichlet approximant $a/q$ with
$q\le Q=\floor{L N^{-\theta/2}}$ and
$|\xi-a/q|\le1/(qQ)$ on a lift. Then $q>N^\theta$,
since $\xi$ is minor. In each block of $\floor{q/2}$
consecutive integers the points $\xi r\bmod1$ are separated
by at least $1/(2q)$. Summing the reciprocal distances
from zero, with the closest point counted trivially, bounds
the parentheses in \eqref{eq:spacing} by
\[
           \ll 1/U+1/q+(U+q)\log(2q)/L .
\]
This is $O(N^{-\theta/2+o(1)})$. After taking a square
root, the dyadic losses and the factor $M/(NH_1)\ll N^{c_2}$
are absorbed by taking $c_2<\theta/10$ sufficiently small.
\end{proof}

\section{Where the Mellin energy can lie}\label{sec:heights}

For the major frequencies we will sample short sums at the
sparse origins $P(n)+h_0$. An estimate that saves only a
power of $\log N$ cannot absorb the ratio of the spacing to
the interval length. We first separate a set of Mellin
heights on which the energy may decay slowly. Its small
measure will allow us to handle it directly at the
polynomial origins.

Let $V_0$ now be a fixed smooth function compactly supported
in $(0,\infty)$. Put
\[
  T=N^{1+\tau},\qquad
  \cR_0=\{a/q\bmod1:(a,q)=1,\ 1\le q\le N^\tau\},
\]
and, for $F$ of the form \eqref{eq:short}, define
\[
  F_\alpha(t)=\sum_m\frac{F(m)e(\alpha m)}{m^{1+it}}V_0(m/M).
\]
Write
$m_\alpha=\|F_\alpha\|_{L^2[-T,T]}$.

\begin{lem}\label{lem:mellin}
For every $A>0$ we have
\begin{align}
  \sup_{\alpha\in\T}m_\alpha^2&\ll_A(\log N)^{-A},
                                             \label{eq:individual}\\
              \sum_{\alpha\in\cR_0}m_\alpha^2&\ll(\log N)^{O_b(1)}.
                                             \label{eq:simul}
\end{align}
For every $\alpha\in\cR_0$ there is a measurable set
$E_\alpha\subset[-T,T]$ with
\begin{equation}\label{eq:rare}
   |E_\alpha|\le N^{1/20},\qquad
   \int_{[-T,T]\setminus E_\alpha}|F_\alpha(t)|^2\,dt
               \ll N^{-10^{-6}} .
\end{equation}
\end{lem}

\subsection{The whole interval of heights}

For finitely supported $b_m$ we use Gallagher's inequality
\cite{Gall} in the form
\begin{equation}\label{eq:gallagher}
 \int_{-T}^T\abs{\sum_m b_m m^{-it}}^2\,dt
 \ll T^2\int_0^\infty
        \abs{\sum_{x<m\le xe^{1/T}} b_m}^2\frac{dx}x .
\end{equation}
Indeed, on taking Fourier transforms in $\log x$ the
interval of length $1/T$ gives a multiplier of modulus
$\gg1/T$ for $|t|\le T$. Apply Plancherel.

To prove \eqref{eq:simul} use
$b_m=F(m)e(\alpha m)V_0(m/M)/m$.
The inner interval has length $O(M/T)$ at $x\asymp M$,
and the fractions in $\cR_0$ are $N^{-2\tau}$-separated.
The additive large sieve \eqref{eq:largesieve} costs
$O(M/T+N^{2\tau})=O(M/T)$ on the sum of squares.
Each $m$ occurs on a set of $\log x$ of length $1/T$.
The result is
\[
              \ll M^{-1}\sum_{m\asymp M}|F(m)|^2
                   \ll(\log N)^{O_b(1)} .
\]

For \eqref{eq:individual}, separate the variable $k$ of $\nu$
by Minkowski's inequality. We pay $|\nu(k)|/k$, and work
with $f$ at height $X=M/k$ and frequency $k\alpha$.
In \eqref{eq:gallagher} replace $V_0(m/X)/m$ on the inner
interval by $V_0(x/X)/x$, with error $O(T^{-2})$ in that
sum since $|f|\le1$. With $K=X/T$, the length of the
interval is comparable to $K$. It suffices to save every
power of $\log N$ in the average over $x\asymp X$ of
\[
             \frac1K\abs{\sum_{x<m\le xe^{1/T}}f(m)e(k\alpha m)}.
\]
We can pass to the square by the trivial bound for this
whole sum.

For $f=\mu$ the input is Matom\"aki, Radziwi\l\l, Shao, Tao
and Ter\"av\"ainen \cite[Corollary~1.2(i)]{MRSTT}.
For $x$ on a dyade of scale $X_1$ and
$X_1^{1/3+\eps}\le K_1'\le X_1^{1-\eps}$, their estimate
for a linear phase on $(x,x+K_1']$ is
$K_1'(\log X_1)^{-D_1}$ outside a set of measure
$O_{D_1,\eps}(X_1(\log X_1)^{-D_1})$, for every $D_1>0$.
An integer coefficient covers the constant phase.
Here $K=X/N^{1+\tau}$ has exponent bounded away from $1/3$
and $1$ relative to $X$, since $N^{d-0.002}\le X\le N^d$.
Round the varying length to a grid of step $K/(\log N)^B$
on the bounded number of relevant dyades. This costs
$O((\log N)^{-B})$ after normalisation. Take $B$ as large
as needed and $D_1$ larger still to cover the
$O((\log N)^B)$ lengths.

For $\lambda$ expand in squares as in Section~\ref{sec:minor}.
Up to $s\le(\log N)^B$, change $x$ to $x/s^2$ and the
frequency to $s^2 k\alpha$. The length restrictions still
hold with a fixed margin. For the tail, integrate the sum of
absolute values in $x$ first. Each multiple of $s^2$ at
height $X$ is counted over length $O(K)$, and there are
$O(X/s^2)$ such multiples. The normalised cost is
$O((\log N)^{-B})$. The arbitrary saving absorbs the
polylogarithmic sum over $k$, proving \eqref{eq:individual}.

\subsection{A power saving off a set of small measure}

For coefficients on $n\asymp U$ with $U$ at most a fixed
power of $N$, we will use
\begin{equation}\label{eq:mv}
 \int_{-2T}^{2T}\abs{\sum_n a_n n^{-1-it}}^2\,dt
 \ll \frac{T+U\log(2U)}{U^2}\sum_n |a_n|^2 .
\end{equation}
Expand the square and use $|\log(n/n')|\gg |n-n'|/U$,
then $2|a_na_{n'}|\le|a_n|^2+|a_{n'}|^2$.
In particular the bound is $N^{o(1)}(1+T/U)$ for
coefficients of size $N^{o(1)}$.

Use \eqref{eq:HB} with $C_0$ large enough for the support
of $V_0$, after discarding $s>N^{1/100}$ in the square
convolution. The discarded coefficients at $m\asymp M$
have size $N^{o(1)}$ and sum of moduli at most
$M N^{-1/100+o(1)}$, so \eqref{eq:mv} bounds their
squared norm by $N^{-1/100+o(1)}$.
Fix $k\le N^{0.002}$ and $s\le N^{1/100}$. Divide the
at most five variables in \eqref{eq:HB} into dyadic
intervals with truncated endpoints. Retain boxes with
product of scales comparable to $M/(ks^2)$.
For $\alpha=a/q$ separate all variables into residue
classes modulo $q$, using at most $q^5$ terms.
The additive phase is constant on each of them.

Mellin inversion of $V_0$ expresses each box as an integral
of products of Dirichlet polynomials, with coefficients
normalised as in \eqref{eq:mv}, at a common height $t+v$.
The outside factor has modulus $|\nu(k)|/(ks^2)$ times
a fixed rapidly decreasing function of $v$.
We may keep $|v|\le N^{2\tau}$ with total error
$O(N^{-100})$ by rapid decay and the trivial bounds for
the sums. Norm estimates for the products pass to the
integral by Minkowski's inequality. In choosing an
exceptional set we must allow for this displacement in $t$.

\subsect{A variable of intermediate length}
If a variable has scale $U$ with
\[
                        N^{0.01}\le U\le L N^{-0.1},
\]
denote its polynomial by $B_U(w)$. For $l=110$ we have
\[
       \int_{-2T}^{2T}(|B_U(w)|^{2l}+|B'_U(w)|^{2l})\,dw
                        \ll N^{o(1)} .
\]
Indeed, apply \eqref{eq:mv} to the two $l$th powers.
Their coefficients before normalisation are of size $N^{o(1)}$
by the divisor bound, including the derivative logarithms,
and $U^l\ge N^{1.1}$. On each unit interval the $2l$th
power of the maximum of $|B_U|$ is bounded by a constant
times the same integral on that interval, by the fundamental
theorem of calculus and H\"older's inequality.
Thus at most $N^{0.0022+o(1)}$ integer unit intervals meeting
$[-T-N^{2\tau},T+N^{2\tau}]$ have maximum above
$N^{-10^{-5}}$. Enlarge each by $N^{2\tau}$ at both ends.
Even taking the union over $k,s$, boxes and residue classes
costs measure at most
\[
              N^{0.002+0.01+0.0022+7\tau+o(1)}<N^{0.02}.
\]
On the complement, $B_U(t+v)$ has modulus at most
$N^{-10^{-5}}$. The product of the other scales satisfies
$M/(ks^2 U)\gg N^{1.078}$. The remaining polynomial has
squared norm at most $N^{o(1)}$ by \eqref{eq:mv}.
The product therefore saves $N^{-2\cdot 10^{-5}+o(1)}$
in squared norm.

\subsect{One or two long variables}
If there is no intermediate length, all M\"obius variables
are small, since $R_0\ll M^{1/3}\ll L N^{-0.1}$.
The product of all small scales and $ks^2$ is
$O(N^{0.072})$, so there are one or two scales above
$L N^{-0.1}$, with constant coefficients restricted to a
progression. The short polynomials are bounded by $O(1)$.
Also exclude $|t|\le N^{0.04}$, so for $w=t+v$ we have
$N^{0.04}/2\le |w|\le 2T$.

With one long variable its scale $U$ is $\gg M N^{-0.072}$.
On the progression the derivative of $-w\log n/(2\pi)$ in
the progression index is monotone and has magnitude
$\asymp |w|q/U=o(1)$. The first derivative test followed
by partial summation thus gives $O(1/|w|)$ for the
normalised sum, hence squared integral $O(N^{-0.04})$.

With two long variables both scales are $\gg N^{0.9}$,
and the larger is $\gg N^{0.974}$ because the product of
the three small scales and $ks^2$ is now $O(N^{0.052})$.
On the smaller scale $U$ the second derivative has size
$\asymp |w|q^2/U^2$. The second derivative test and partial
summation bound the normalised sum by
\[
               \ll\frac{\sqrt{|w|}}U+
                         \frac1{q\sqrt{|w|}}\ll N^{-0.02}.
\]
The squared integral of the other factor is at most
$N^{0.026+\tau+o(1)}$ by \eqref{eq:mv}. This still gives a
power saving for the product.

Finally the residue classes cost at most $N^{10\tau}$
in squared norm, the dyadic losses are polylogarithmic,
and $\sum_{k,s}|\nu(k)|/(ks^2)\ll(\log N)^{O_b(1)}$.
The discarded heights have total measure at most $N^{1/20}$
for large $N$. This proves \eqref{eq:rare} and completes
Lemma~\ref{lem:mellin}.

\section{Sampling at polynomial values}\label{sec:sample}

We use Lemma~\ref{lem:mellin} to treat many shallow rational
twists at once. The extreme points of a short interval need
some care, since we want to use a single estimate for all
frequencies in the quadratic form.

\begin{lem}\label{lem:sample}
Let $J_0=(h_0,h_0+K]\cap\Z$ with integer endpoints,
$-CL-1\le h_0\le CM$ and $K\asymp L N^{-\tau/2}$.
For $\alpha\in\cR$ put
\[
 V_\alpha(n)=\frac1K\sum_{h\in J_0} F(P(n)+h)e(\alpha h).
\]
Then for every $A>0$ and all complex $b_\alpha$,
\begin{equation}\label{eq:sample}
       \frac1N\sum_{n\in I}\abs{\sum_{\alpha\in\cR}
                                     b_\alpha V_\alpha(n)}^2
             \ll_A(\log N)^{-A}\sum_\alpha |b_\alpha|^2 .
\end{equation}
\end{lem}

\begin{proof}
Normalise $\sum|b_\alpha|^2=1$. Choose $V_0$ in
Lemma~\ref{lem:mellin} equal to one on a fixed compact
interval in $(0,\infty)$ containing all the relevant
$(P(n)+u)/M$. Choose a Schwartz function $\psi$ of integral
one with $\wh\psi(t)=\int\psi(v)e^{-itv}\,dv$ supported on
$[-1,1]$. Write $B_\alpha(t)=\wh\psi(t/T)F_\alpha(t)/(2\pi)$.

\subsect{Inverting at finite height}
We have
\begin{align}
 V_\alpha(n)
 &=\frac{e(-\alpha P(n))}{K}\int_{h_0}^{h_0+K}
     \int_{-T}^T B_\alpha(t)(P(n)+u)^{it}\,dt\,du
             \notag\\
 &\hspace{12mm}+O\left(N^{o(1)}\frac{1+M/T}K\right).
                                                  \label{eq:invert}
\end{align}
Indeed, with $x=P(n)+u$ the inner integral replaces each
mass at $m$ by $T\psi(T\log(x/m))/m$ times its coefficient.
Write $I_n=(P(n)+h_0,P(n)+h_0+K]$. On setting
$v=T\log(x/m)$ the error before division by $K$ is at
most $N^{o(1)}$ times
\[
 \int |\psi(v)|\sum_{m\asymp M}
 \abs{e^{v/T}\ind_{I_n}(m e^{v/T})-\ind_{I_n}(m)}\,dv.
\]
For $|v|\le T$ the sum is $O(1+M|v|/T)$ by moving the
two endpoints and estimating the change of the multiplier.
For the remaining $v$ it is $O(M)$ since $e^{v/T}$ is
bounded whenever $me^{v/T}$ belongs to $I_n$ and $m\asymp M$.
This proves \eqref{eq:invert}. Summed against $b_\alpha$,
the error is $O(N^{\theta-\tau/2+o(1)})$.

Next discard the complement of $E_\alpha$ in \eqref{eq:invert}.
By Cauchy--Schwarz in $u$, bounded overlap of the $I_n$,
and Plancherel in $\log x$, the squared cost per frequency
in the normalised mean over $n$ is at most
\[
 \ll\frac1{NK}\int_{x\asymp M}
        \abs{\int_{[-T,T]\setminus E_\alpha}B_\alpha(t)x^{it}\,dt}^2dx
 \ll\frac M{NK}N^{-10^{-6}}\ll N^{\tau/2-10^{-6}} .
\]
Cauchy--Schwarz over the $O(N^{2\theta})$ fractions gives
a power saving. This is the only step where the density
loss $L/K$ multiplies the Mellin energy.

\subsect{Inner products on the sparse set}
For the retained part apply Jensen's inequality in $u$.
It suffices to prove \eqref{eq:sample} with $V_\alpha(n)$
replaced by
\[
       W_\alpha(n,u)=e(-\alpha P(n))
          \int_{E_\alpha}B_\alpha(t)(P(n)+u)^{it}\,dt
\]
uniformly for each $u\in[h_0,h_0+K]$.
Majorise the average in $n$ by extending it with a
nonnegative smooth weight $w(n/N)$, compactly supported
in $(0,\infty)$ and equal to one on $[1,2]$.
The inner products involve the kernels
\[
 G(r,z;u)=\frac1N\sum_n w(n/N)e(rP(n))(P(n)+u)^{iz},
 \qquad r=\alpha'-\alpha,\quad z=t-t'.
\]
With $q\le N^{2\theta}$ the reduced denominator of $r$
(and $q=1$ for $r=0$), and $\kappa=2^{-d}$, we claim that
\begin{equation}\label{eq:gram}
 |G(r,z;u)|\ll
 \begin{cases}
  q^{-\kappa}(1+|z|)^{-2}+N^{-1/2},& |z|\le N^{1/3},\\
  N^{-0.08},&N^{1/3}<|z|\le2T .
 \end{cases}
\end{equation}

Set $\phi(x)=\log((P(Nx)+u)/M)$ on a fixed compact
subinterval of $(0,\infty)$ containing the support of $w$.
Its derivatives of every fixed positive order are bounded,
and $\phi'$ is bounded below by a positive constant.
For $|z|\le N^{1/3}$ separate the progressions modulo $q$.
Up to a scalar of modulus one the kernel equals
\[
 \left(\frac1q\sum_{a\bmod q}e(rP(a))\right)
         \int w(x)e^{iz\phi(x)}\,dx+O(q(1+|z|)/N),
\]
by the variation bound for a Riemann sum. Twice integrating
by parts gives the asserted decay in $z$. We give the short Weyl differencing
argument for the complete sum. Put $A_d=[x^d]P$ and
$q_0=q/(q,d!A_d)$. Raising the modulus of that normalised
sum to $2^{d-1}$ and differencing $d-1$ times bounds the
result by
\[
  \Prob_{h_1,\ldots,h_{d-1}\bmod q}
            (q_0\mid h_1\cdots h_{d-1})
       \le d_{d-1}(q_0)/q_0 .
\]
Indeed, at each step use
$|\E_x u(x)|^2=\E_{h,x}u(x+h)\overline{u(x)}$
on $\Z/q\Z$ and Cauchy--Schwarz in the preceding steps.
The last linear coefficient is $r d!A_d h_1\cdots h_{d-1}$,
so the final average vanishes unless the divisibility holds.
For the inequality distribute the prime powers of $q_0$
among the $d-1$ factors, allowing a power to be split.
Each given distribution has probability $1/q_0$.
This proves the first case since $q_0\gg_P q$.

For the other case observe that
\[
  \phi''(x)=
   \frac{d A_d x^{d-2}((d-1)u/M-A_d x^d)}
        {(A_d x^d+u/M)^2}+O_P(N^{-1}).
\]
The term $b(x)=(d-1)u/M-A_d x^d$ may vanish, but $|b'|$
is bounded below. Discarding $|b(x)|\le N^{-0.09}$
costs $O(N^{-0.09})$ in the average.
Split the remainder into $O(\log N)$ intervals on which
$|b(x)|\asymp b_0\ge N^{-0.09}$, so $|\phi''|\asymp b_0$
with a constant sign. Apply the second derivative test
on each progression modulo $q$, followed by partial
summation for $w$. After summing the progressions and
dividing by $N$, each interval contributes at most
\[
             \ll q\frac{\sqrt{|z| b_0}}{N}
                            +\frac1{\sqrt{|z| b_0}} .
\]
These terms are $O(N^{-1/2+\tau/2+2\theta})$ and
$O(N^{-(1/3-0.09)/2})$ respectively. This proves
\eqref{eq:gram}, including for $u$ comparable to $M$.

\subsect{Summing the matrix}
Write $\langle\cdot,\cdot\rangle_w$ for the inner product
with measure $w(n/N)/N$. It follows that
\[
  |\langle W_\alpha,W_{\alpha'}\rangle_w|
         \ll (q^{-\kappa}+N^{-0.03})m_\alpha m_{\alpha'} .
\]
For the main term use the $L^1$ norm of $(1+|z|)^{-2}$
in the double integral by Young's inequality. For the errors
use $\|B_\alpha\ind_{E_\alpha}\|_1\ll N^{1/40}m_\alpha$
twice, using \eqref{eq:rare}. The small measure is essential
to absorb this cost in $N^{-0.08}$.

By \eqref{eq:simul}, $\sum|b_\alpha|m_\alpha$ is bounded
by a fixed power of $\log N$. Choose $R=(\log N)^{B_3}$
with $B_3$ sufficiently large in terms of this power,
$\kappa$ and $A$. The error and the pairs with $q>R$
are then admissible. For each $\alpha$, there are
$O(R^2)$ neighbours $\alpha'$ with $q\le R$, since their
differences from $\alpha$ have denominators at most $R$.
By symmetry and $2|b_\alpha b_{\alpha'}|\le
|b_\alpha|^2+|b_{\alpha'}|^2$ their total contribution
is $O(R^2\sup m_\alpha^2)$. Apply \eqref{eq:individual}
with a sufficiently large exponent. This proves
\eqref{eq:sample}.
\end{proof}

\subsection{Combining nearby frequencies}

\begin{proof}[Proof of Proposition~\ref{prop:test}]
Fix the exponents $\tau,\theta$ from \eqref{eq:par} and
$\gamma,c_2$ from Lemma~\ref{lem:minor}. Choose $c_1>0$
so that
\[
             c_1<c_2,\qquad
             c_1 K_1<\min(\theta,\gamma/2).
\]
The minor terms of \eqref{eq:vnorm} give
$O(Z^{K_1}(\log N)N^{-\gamma})$ by Lemma~\ref{lem:minor}.
Let $v^+$ be the sum of the remaining terms, and write
$\alpha(\xi)$ for the unique centre of each major frequency.

Divide $J$ into intervals $J_i=(h_i,h_i+K_i]\cap\Z$
with $K_i\asymp L N^{-\tau/2}$. There is room for this
since $H\ge L N^{-c_1}$. On $J_i$ put
\[
 d_{i,\alpha}=\sum_{\alpha(\xi)=\alpha}
                z_\xi e((\xi-\alpha)h_i),
 \qquad w_i(h)=\sum_\alpha d_{i,\alpha}e(\alpha h).
\]
Then
\[
       |v_h^+-w_i(h)|
          \ll Z^{K_1}(\log N) N^{\theta+c_1-\tau/2}
          \ll N^{-\tau/4}.
\]
This covers the $N^{o(1)}$ bound for $F$. Moreover
\begin{equation}\label{eq:block}
         \sum_i\frac{K_i}H\sum_\alpha |d_{i,\alpha}|^2
                      \ll (\log N)^d .
\end{equation}
Indeed, Parseval and \eqref{eq:vnorm} bound the mean square
of $v^+$ on $J$, hence also that of the piecewise approximation.
On each $J_i$ the mean square of $w_i$ differs from
$\sum_\alpha|d_{i,\alpha}|^2$ by at most
$O(N^{4\theta}/K_i)$ times that sum. Use the geometric
sum bound $O(N^{2\theta}/K_i)$ for each off-diagonal
inner product and count $O(N^{2\theta})$ fractions.

Apply Cauchy--Schwarz in $n$ and Lemma~\ref{lem:sample}
on each $J_i$. The normalised contribution there is
$O_B((\log N)^{-B}(\sum_\alpha|d_{i,\alpha}|^2)^{1/2})$
for every $B>0$. Average with weights $K_i/H$ and use
\eqref{eq:block}. Taking $B>A+d/2$ proves the proposition,
and with it Theorem~\ref{thm:tail}.
\end{proof}

\section{An alternative using twisted Dirichlet series}\label{sec:analytic}

For a completely multiplicative function $g$ with $|g|\le1$
satisfying \textup{(U)}, we can save a power at every single frequency.
This gives the upper bound of Theorem~\ref{thm:sharp} and
will help interpret the example in the last section.

Let $F=g*\nu$ with $\nu$ as in \eqref{eq:short}.
Choose a smooth compactly supported $V$ on $(0,\infty)$
equal to one on the relevant range of $(P(n)+h)/M$, and put
\[
             \cF(\xi)=\sum_m F(m)V(m/M)e(m\xi).
\]
We first show that for $2\le K\le M$,
\begin{equation}\label{eq:arc}
 \sup_{\beta\in\T}
   \int_{\normT{\xi-\beta}\le1/K}|\cF(\xi)|^2\,d\xi
       \ll_{\eps,g} N^{0.002} M^{1+\eps}/\sqrt K
                         \qquad(\eps>0).
\end{equation}
For $F=g$ we can omit $N^{0.002}$ and use any height
$X\ge2$ in place of $M$, with $2\le K\le X$.

\subsect{Additive twists and Mellin inversion}
Choose a reduced fraction $a/q$, $q\le\sqrt K$, within
$2/(q\sqrt K)$ of $\beta$. The arc lies in
$\xi=a/q+v$ with $|v|\le3/(q\sqrt K)$. The Dirichlet series
$D_{a,q}(z)=\sum_m F(m)e(am/q)m^{-z}$ continues holomorphically
to $\Re z>1/2$ and for $\Re z\ge1/2+\eta$ satisfies
\begin{equation}\label{eq:additive}
 D_{a,q}(z)\ll_{\eta,\eps,g}
       N^{0.001+\eps}\sqrt q\,(q(2+|\Im z|))^\eps .
\end{equation}
First consider the additive twist of $g$ with any integer
numerator. Split by $(m,q)=r$, $m=r\ell$, and expand the
exponential in characters on the units modulo $q/r$.
The sum of the moduli of the expansion coefficients is at
most $\sqrt{q/r}$ by Parseval. The remaining factors are
$g(r)r^{-z}$ and the series in \textup{(U)}. Summing
over $r\mid q$ costs at most a divisor factor in addition
to $\sqrt q$. For $F$ sum the bounds for numerators $ak$
with weights $|\nu(k)|k^{-\Re z}$. Their sum is at most
$N^{0.001+o(1)}$, proving \eqref{eq:additive} with a
rescaling of $\eps$.

Shift the Mellin inversion for $V(x/M)e(vx)$ to
$\sigma=1/2+\eta$ and truncate at
$T_1=M^\eta M/(q\sqrt K)$. To justify this, after setting
$x=My$ the oscillating part has phase $2\pi vMy+t\log y$.
For $|t|>T_1$ its first derivative has magnitude $\gg |t|$
on the support, with higher derivatives $O_j(|t|)$.
Repeated integration by parts gives $O_{j,V}(M^\sigma |t|^{-j})$
on this line and the corresponding bound in the strip
used for the shift. By \eqref{eq:additive} and $T_1\ge M^\eta$
the truncated error is $O_{\eta,V,g}(M^{-10})$.

The truncated expression for $\cF(a/q+v)$ is a Fourier
transform in $v$ of the function
\[
   V(x/M)x^{\sigma-1}\frac1{2\pi}
            \int_{-T_1}^{T_1}D_{a,q}(\sigma+it)x^{it}\,dt .
\]
Integrate its square over the whole real line in $v$.
Plancherel, followed by Plancherel in $\log x$, gives
\[
    \ll M^{2\sigma-1}
            \int_{-T_1}^{T_1}|D_{a,q}(\sigma+it)|^2\,dt .
\]
Since $T_1q=M^{1+\eta}/\sqrt K$, choosing $\eta$ and then
the exponent in \eqref{eq:additive} sufficiently small
in terms of $\eps$ proves \eqref{eq:arc}.

\subsect{One frequency in the array}
Take a subinterval $J_1$ of length $K\asymp H'$, $K\le L$,
and write $A(\xi)=\sum_{n\in I}a_n e(-\xi P(n))$.
On any arc of length $1/K$,
\[
                     \int |A(\xi)|^2\,d\xi\ll_P N/K.
\]
Majorise the arc by a smooth bump at that scale and use
$|P(n)-P(l)|\gg L|n-l|$. Each row of the resulting matrix
has sum of moduli $O(K^{-1}\sum_j(1+|j|)^{-2})$.

The sum with column weight $e(\beta h)$ is the integral
over $\T$ of $\cF(\xi) A(\xi)\sum_{h\in J_1} e((\beta-\xi)h)$.
On successive arcs of length $1/K$ starting at $\beta$
the last factor costs $O(K/(1+j))$ at distance $j$ arcs.
Using \eqref{eq:arc} and Cauchy--Schwarz on each arc
and absorbing the logarithm gives
\begin{equation}\label{eq:oneA}
 \frac1{NK}\abs{\sum_{n\in I,\ h\in J_1}
        a_n e(\beta h)F(P(n)+h)}
         \ll_{\eps,g} N^{0.001}M^\eps
                          (L/K)^{1/2}K^{-1/4}.
\end{equation}
For $F=g$ the factor $N^{0.001}$ can be omitted.

Partition $J$ as in Lemma~\ref{lem:minor}. For $D\le N^c$
with $c$ small and $\eps$ small in terms of $d$, the
last bound saves a fixed power of $N$. For $g(1-W)$
the convolution is exact, with $k\le Z^8$. Summing
against \eqref{eq:vnorm} and decreasing $c$ once more
gives the power-saving case of Lemma~\ref{lem:last}.
This proves the upper bound of Theorem~\ref{thm:sharp}.

\subsection{The implication of Dirichlet GRH}

Assume for this subsection that Dirichlet $L$-functions
have no zeros in $\Re z>1/2$. We recall why this implies
\begin{equation}\label{eq:recipL}
      1/L(z,\chi)\ll_{\eta,\eps}(q(2+|\Im z|))^\eps
      \qquad(\Re z\ge1/2+\eta)
\end{equation}
for every $\eps>0$, $0<\eta<1/4$. For a principal character
multiply $L$ by $(z-1)/(z+1)$ to remove its pole, and
otherwise leave it unchanged. In the disc of centre $2+it$
and radius $3/2-\eta/4$ this holomorphic nonvanishing
function has a logarithm. Its real part is at most
$O_\eta(\log(q(2+|t|)))$ by a polynomial growth bound.
For nonprincipal characters use partial summation and
$|\sum_{n\le x}\chi(n)|\le q$. In the principal case use
the integral formula for $\zeta(z)-z/(z-1)$ obtained by
integrating $\floor x-x$ against $z x^{-1-z}$ on
$[1,\infty)$, and bound the finite Euler product trivially.

Take the branch given near the centre by the Euler product
and the pole removal factor when present. Its modulus is
bounded on the disc of radius $1/2$. Borel--Carath\'eodory
bounds its modulus on the radius $3/2-\eta/2$ by
$O_\eta(\log(q(2+|t|)))$. The three circles theorem on the
radius $3/2-\eta$ now gives a power strictly less than one
of this logarithm. Exponentiating gives \eqref{eq:recipL}
since the factor $(z-1)/(z+1)$ is bounded in this half-plane.
Absolute convergence suffices to the right of these discs.

It follows that $\lambda$ satisfies \textup{(U)}, by
$F_\lambda(z,\chi)=L(2z,\chi^2)/L(z,\chi)$.
For $\mu$ the proof of \eqref{eq:additive} remains valid
with one change. In the expansion at $(m,q)=r$, the
series for the character $\chi$ modulo $q/r$ is
\[
       \sum_{\ell\ge1}\mu(r\ell)\chi(\ell)\ell^{-z}
            =\frac{\mu(r)}{L(z,\chi\chi_{0,r})}
                  \quad(\Re z>1),
\]
where $\chi_{0,r}$ is the principal character modulo $r$.
The product is viewed modulo $q$. Both sides vanish if
$r$ is not squarefree, and otherwise the principal character
enforces $(\ell,r)=1$. This proves \eqref{eq:arc} and
\eqref{eq:oneA} for $\mu$ and its short convolutions as well.
The error from the truncation in Section~\ref{sec:short}
is $O(N^{-2c})$ on decreasing $c$ if necessary, so the
power-saving case of Lemma~\ref{lem:last} applies again.

This proves the first statement of Corollary~\ref{cor:power}.
For $H\le M$ take $t=\delta\log N$ in the resulting tail
bound, with $2C_*\delta<\eps$. We may take $\sigma=1$ or,
on the primes, their number in $I$ divided by $N$.
In the latter case $\log(1/\sigma)=O(\log\log N)$.
Thus \eqref{eq:exception} holds throughout this range.
We treat larger $H$ in the next section.

\section{Translations beyond the polynomial height}\label{sec:long}

For $H\ge M$, the row sum as a function of $h$ can be
extended in mean square to all integer $h$ at a bounded
cost. This simplifies the problem. A new difficulty for
very large $H$ is that the frequency resolution $1/M$
corresponds to intervals that are short even on a logarithmic
scale relative to $H$.

\begin{thm}\label{thm:long}
Let $f=\lambda$ or $\mu$ and let $J$ satisfy
\eqref{eq:origin} with $H\ge M$. Uniformly for these $H,J$
and for all row weights,
\begin{equation}\label{eq:longqual}
                  \E_{h\in J}|C_h(f,a)|^2=o(1).
\end{equation}
If $\sum_{n\in I}|a_n|\le \sigma N$ with
$(\log N)^{-B_0}\le\sigma\le1$, we have the following
quantitative estimates for fixed $B_0\ge0$,
$0<\eps<1/3$, every $A>0$ and each fixed $B\ge d$.
\begin{align}
  \E_{h\in J}|C_h(f,a)/\sigma|^2
       &\ll_{A,\eps,B_0}(\log N)^{-A}
                     &&(M\le H\le M^{3-\eps}),\label{eq:cubic}\\
 \Prob_{h\in J}\{|C_h(f,a)|>\sigma K_0(\log N)^{-1/3+\eps}\}
       &\ll_{A,B,\eps,B_0}(\log N)^{-A}
                     &&(M\le H\le N^B),\label{eq:poly}
\end{align}
where $K_0$ can depend on $P,C,B,\eps$ and is independent of $A$.
\end{thm}

\subsection{Local Fourier mass}

For a finitely supported $g$ on the integers, let
$\wh g(\xi)=\sum_m g(m)e(m\xi)$.
Extending the sum in $h$ and applying Parseval gives
\begin{equation}\label{eq:longparseval}
 \E_{h\in J}|C_h(g,a)|^2
 \le \frac1H\int_\T |A_N(\xi)|^2|\wh g(\xi)|^2\,d\xi,\qquad
 A_N(\xi)=\frac1N\sum_{n\in I}a_n e(-\xi P(n)).
\end{equation}
For any fixed $D_0>0$, the set $|A_N|\ge(\log N)^{-D_0}$
is covered by $(\log N)^{O_{D_0,P}(1)}$ arcs of length
$1/M$, by Lemma~\ref{lem:spectrum} with $V=0$ and
$Z=\log N$. Thus if $\sum_m|g(m)|^2\ll H(\log N)^{O(1)}$,
to save every power of the logarithm in \eqref{eq:longparseval}
it suffices to show
\begin{equation}\label{eq:localmass}
   \int_{\normT{\xi-\beta}\le1/M}|\wh g(\xi)|^2\,d\xi
      \ll_{D_1} H(\log N)^{-D_1}
\end{equation}
for every $D_1>0$, uniformly in $\beta$.
Here $D_0$ is chosen first. A useful bound for this integral,
when $K$ is a positive integer with $K\le M/4$, is
\begin{equation}\label{eq:localshort}
       \ll \frac1{K^2}\sum_{x\in\Z}
          \abs{\sum_{x<m\le x+K}g(m)e(\beta m)}^2 .
\end{equation}
Apply Parseval in $x$ and note that the length $K$
Dirichlet kernel centred at $\beta$ has modulus $\gg K$
on the indicated arc.

For \eqref{eq:longqual} take $g=f\ind_{[1,C_1H]}$
with $C_1$ sufficiently large. It suffices to have
$o(H)$ in \eqref{eq:localmass}, since for fixed $\eta>0$
the set $|A_N|\ge\eta$ is covered by $O_{\eta,P}(1)$
such arcs. For $f=\lambda$, take $K=\floor{\sqrt M}$
in \eqref{eq:localshort} and use Matom\"aki, Radziwi\l\l\
and Tao \cite[Theorem~1.3]{MRT}. Their mean absolute bound,
divided by the length $K$ and the range of origins $X$,
is $O(\log\log K/\log K+(\log X)^{-1/700})$ for
$10\le K\le X$, uniformly in the fixed frequency. Take
$X\asymp H$ covering the support. Real and integer origins
give the same sums away from endpoints for integer $K$.
Use the trivial bound to pass to the square, with a
boundary cost $O(K)$ in \eqref{eq:localshort}.

For $\mu$ use $\mu(m)=\sum_{s^2\mid m}\mu(s)\lambda(m/s^2)$.
For fixed $s$ write $x=s^2 y+r$, $0\le r<s^2$. The new
length is $\floor{(K+r)/s^2}$ and the frequency is
$\beta s^2$, so the same argument applies on each progression.
The sum of the absolute tail for $s>S_0$ over origins is
$O(HK/S_0)$ by counting multiples. Use the trivial bound
for the whole $\mu$ sum when passing to squares.
Let $N\to\infty$ and then $S_0\to\infty$. This proves
\eqref{eq:longqual} on letting $\eta\to0$.

\subsect{When the interval theorem applies directly}
For \eqref{eq:cubic} and \eqref{eq:poly}, $H\le N^{O(1)}$.
Use a smooth dyadic partition with weights $V(m/X)$
compactly supported in a fixed positive interval in $m/X$,
up to the height $C_1H$. This can be obtained by telescoping
a smooth cutoff which is one near zero, starting above all
the required arguments. We may discard
$m\ll H/(\log N)^{D_2}$ with $D_2$ as large as needed.
Indeed the functions to be truncated below are bounded by
a fixed divisor function, and Parseval bounds the loss in
squared norm by $O((\log N)^{-D_2+O(1)})$ after division
by $H$. For the other pieces we have
\[
          H/(\log N)^{D_2}\ll X\ll H .
\]
It suffices to establish \eqref{eq:localmass} with $X$ in
place of $H$ for each such piece and sum the norms.

In the range of \eqref{eq:cubic}, take $K\asymp M^{1-\eps/6}$
in \eqref{eq:localshort}. Then $X^{1/3+\delta}\le K\le
X^{1-\delta}$ for some $\delta>0$ depending on $\eps$.
For $g(m)=f(m)V(m/X)$, replacing $V(m/X)$ by $V(x/X)$
on the short interval costs $O(K/X)$ after normalisation.
An integer length makes the unweighted interval sum constant
on each half-open unit interval of real origins.
Use \cite[Corollary~1.2(i)]{MRSTT} and remove squares as
in the proof of \eqref{eq:individual}. This gives
\eqref{eq:localmass} and proves \eqref{eq:cubic}, since the loss $\sigma^{-2}$
is polylogarithmic.

\subsection{Forcing a prime factor at larger heights}

For \eqref{eq:poly} use \eqref{eq:wdef} with dyadic
\[
       Y\asymp\exp((\log N)^{2/3+\eps}),\qquad
       Z\asymp N^{1/1000}.
\]
Apply Lemma~\ref{lem:sparse} with $w_n=|a_n|$.
The part $fW$ costs $O(\sigma(\log N)^{-1/3+\eps})$
on each column outside a proportion $O(1/(\sigma Y))$. It remains to prove
\eqref{eq:localmass} for the dyadic pieces of $f(1-W)$.

Let $\cS$ be the set of $s>1$ with $c_s\ne0$. All are
squarefree and satisfy $Y\le s\le Z^8$. Since $c_s=\mu(s)$,
the piece of interest is, up to a negligible error,
\begin{equation}\label{eq:largepiece}
                     g(m)=-V(m/X)\sum_{\substack{s\in\cS\\s\mid m}}f(m/s).
\end{equation}
This is exact for $\lambda$. For $\mu$ the error is bounded
by a constant times $d_2(m)$ and supported on integers with
$p^2\mid m$ for some $p\ge Y$. There are $O(X/Y)$ of them.
Cauchy--Schwarz and $\sum_{m\ll X}d_2(m)^4\ll X(\log X)^{15}$
bound the squared norm of the error by
$O(XY^{-1/2}(\log X)^8)$, sufficient by Parseval.

\subsect{Away from small denominators}
Take $K=\floor{N^{1/2}}$ in \eqref{eq:localshort}.
We fix the required exponent $D_1$ first and choose
$D_3$ sufficiently large in terms of it.
Suppose no fraction with denominator $q\le(\log N)^{D_3}$
is within $2(\log N)^{D_3}/K$ of $\beta$.
To bound \eqref{eq:localshort} it suffices to save
an arbitrarily prescribed logarithmic power in the mean
absolute value of the normalised short sums. The fourth
moment for $x\asymp X$ is polylogarithmic by Jensen and
the bound for $d_2^4$. More precisely
$\|u\|_2^2\le\|u\|_1^{2/3}\|u\|_4^{4/3}$ for the
normalised sums on this probability space.

By duality use arbitrary $|b_x|\le1$ and put
\[
           G(m)=V(m/X)K^{-1}\sum_{m-K\le x<m}b_x .
\]
This weight is bounded and has total variation $O(X/K)$.
For a dyadic piece $s\asymp U$, $Y/2\le U\le Z^8$,
apply Cauchy--Schwarz in $r$ to
\[
      \sum_{\substack{s\in\cS\\s\asymp U}}\sum_{r\asymp X/U}
                        f(r)G(sr)e(\beta sr).
\]
The calculation of \eqref{eq:spacing} now has $K$ in
place of $L$, since the variation is $O(X/K)$.
Use Dirichlet approximation of order
$\floor{K/(\log N)^{D_3}}$. The square of the sum
divided by $X^2$ is at most
\[
              \ll 1/U+1/q+(U+q)\log(2q)/K
\]
with $(\log N)^{D_3}<q\le K/(\log N)^{D_3}$.
There is no $N^{o(1)}$ loss here since both coefficients
are bounded by one. This absorbs the dyadic losses by
choosing $D_3$ large enough.

\subsect{Near small denominators}
It remains to consider $\xi=a/q+v$ with
$q\le(\log N)^{D_3}$ and $|v|\le3(\log N)^{D_3}/K$.
Let $V_1$ be smooth with compact positive support and
equal to one on the support of $V$. Put
\[
  D(t)=\sum_{s\in\cS}\sum_{r\ge1}
       \frac{f(r)e(asr/q)}{(sr)^{1+it}}V_1(sr/X),
           \qquad T_1=X N^{1/20}/K.
\]
We need
\begin{equation}\label{eq:largeheight}
                \int_{-T_1}^{T_1}|D(t)|^2\,dt\ll_E(\log N)^{-E}
                      \qquad(E>0).
\end{equation}
Indeed, by Mellin inversion, $-\wh g(a/q+v)$ is the integral
of $D(t)\int_0^\infty V(x/X)e(vx)x^{it}\,dx$ against
$dt/(2\pi)$. As in Section~\ref{sec:analytic}, integrations
by parts truncate at $T_1$ with error $O_B(X^{-10})$,
since $T_1/(1+|v|X)\gg N^{1/20}/(\log N)^{D_3}$ and
$X\ll N^B$. Plancherel in $v$ and in $\log x$ then give
$O(X)$ times \eqref{eq:largeheight} for the integral
of the squared modulus of the truncated expression.

Split $s,r$ into dyadic pieces of scales $U,R$ with
$UR\asymp X$, then into progressions modulo $q$.
We have $R\gg X N^{-0.008}\gg T_1 N^{0.4}$.
Separate $V_1$ by Mellin inversion, keeping shifts of size
at most $N^{0.01}$ by rapid decay. As in the proof of
\eqref{eq:rare}, it suffices to bound the squared integral
on $|w|\le 2T_1$ of each product
\begin{equation}\label{eq:largeproduct}
   \left(\sum_{\substack{s\in\cS,\ s\asymp U\\s\equiv b\bmod q}}
         s^{-1-iw}\right)
   \left(\sum_{\substack{r\asymp R\\r\equiv c'\bmod q}}
         f(r)r^{-1-iw}\right).
\end{equation}
All splitting costs are polylogarithmic.
The second factor has squared integral $O(\log N)$ by
\eqref{eq:mv}.

For $|w|\le(\log N)^{D_4}$, this second factor is
$O_{F_1}((\log N)^{-F_1})$ for any $F_1>0$.
For $\mu$, write $r=(c',q)\ell$, and expand the condition
on $\ell$ in characters. Apply \cite[Lemma~3.9(ii)]{MSTT}
on the dyadic scale of $\ell$ with its parameter $\alpha=1$,
then use partial summation to change the weight
$\ell^{-1/2-iw}$ to $\ell^{-1-iw}$. The multiplier of
$\ell$ in the M\"obius function and the modulus are both
polylogarithmic. For $\lambda$ expand in squares, keeping
$s_0^2\mid r$ with $s_0$ at most a large power of $\log N$.
For each such $s_0$ the condition on $r/s_0^2$ is empty
or a single progression of modulus dividing $q$.
The tail beyond $s_0>S_0$ costs $O(1/S_0)$ in the harmonic
sum. The first factor of \eqref{eq:largeproduct} is
bounded. We choose $F_1$ after $D_4$.

For $(\log N)^{D_4}\le |w|\le 2T_1$ we will save an
arbitrary prescribed power $(\log N)^{-F_2}$ on the
\emph{first} factor by choosing $D_4$ sufficiently large.
Write $s=pv'$ with $p$ its smallest prime factor. Fix $v'$
and the band of $p$ in \eqref{eq:wdef}. The restrictions on
the numbers of factors in the bands are now decided, and
the size and ordering restrictions on $p$ give an interval.
All prime factors of $s$ exceed $q$. Thus the residue
condition on $p$ either is empty or gives a reduced class.
After splitting $p$ into dyadic intervals of scale $P_0$
and expanding in characters, apply
\cite[Lemma~3.9(iii)]{MSTT}. We may use height parameter
$N^{B+2}$ there, since for large $N$,
\[
            P_0\ge Y/2>
            \exp\big((\log(N^{B+2}))^{2/3+\eps/2}\big).
\]
With lower height $(\log N)^{D_4}$, that estimate and
partial summation give
$O((\log N)^{-D_4}+(\log N)^{-F_3})$ for the sum of
$\chi(p)p^{-1-iw}$ on each such interval, with $F_3$
arbitrarily large. This is the Vinogradov--Korobov input
that determines our choice of $Y$. Sum over the bands,
the dyadic intervals and $v'$ at polylogarithmic cost
using $\sum_{v'\le Z^8}1/v'\ll\log N$.
Multiply the resulting uniform bound by the $L^2$ bound
for the second factor. This proves \eqref{eq:largeheight}.

We have established \eqref{eq:localmass} for
\eqref{eq:largepiece}. Inserting this in
\eqref{eq:longparseval} and applying Markov's inequality
proves \eqref{eq:poly} and completes
Theorem~\ref{thm:long}.

\subsection{The power bound under the analytic hypothesis}

\begin{proof}[Completion of the proof of Corollary~\ref{cor:power}]
Under Dirichlet GRH, for $M\le H\le N^B$ there is some
$\gamma>0$ such that
\begin{equation}\label{eq:longpower}
             \E_{h\in J}|C_h(f,a)|^2\ll_{B} N^{-\gamma}.
\end{equation}
The same holds for any $g$ satisfying \textup{(U)}, with
constants allowed to depend on $g$.

In the smooth dyadic decomposition leading to
\eqref{eq:localmass}, we can now discard $m\ll H N^{-1/4}$
with cost $O(N^{-1/4})$ in the squared norm by Parseval
and boundedness. On the other pieces of scale
$X\gg H N^{-1/4}$, take $K=N$ in \eqref{eq:arc} with no
short convolution and $X$ in place of $M$.
Since $X\ll N^B$, every arc of length $1/M$ has mass
$O_B(XN^{-3/8})$ on choosing the exponent there
less than $1/(8(B+1))$.

By Lemma~\ref{lem:spectrum} with $Z=N^\rho$ and threshold
$1/Z$, the set $|A_N|\ge N^{-\rho}$ can be covered by
$O_P(N^{b\rho})$ such arcs for some fixed $b=b(P)$ and
every sufficiently small fixed $\rho>0$. Take $b\rho<1/8$.
The corresponding integral in \eqref{eq:longparseval}
before division by $H$ is $O_B(XN^{-1/4})$ on this set.
Its complement costs $O(XN^{-2\rho})$ by Parseval.
The square roots sum geometrically over $X$, proving
\eqref{eq:longpower}.

To pass to the maximum, take a grid including both endpoints
of $I$ in the ordered list of inputs, or in the ordered
list of primes of $I$, with gaps comprising at most an
$\eps/4$ proportion of the list. We may assume $0<\eps<1$.
Test \eqref{eq:longpower} with the weights restricted to
each of the $O_\eps(1)$ grid prefixes, using Markov's
inequality at threshold $\eps/4$ relative to the list size.
The squared normalisation costs at most $O((\log N)^2)$.
The union of the exceptions thus has proportion
$O_{\eps,B}(N^{-\gamma/2})$. Elsewhere taking differences
of prefixes and allowing for the two endpoints gives
\eqref{eq:exception}, after reducing $\delta'$ if needed.
\end{proof}

\section{Many input lengths for the same translation}\label{sec:maximal}

We can now use the strength of the exceptional set estimates.
In Theorem~\ref{thm:tail} the translation interval is
chosen in relation to a dyadic row scale. Here we reverse
the roles and let the input length depend on the translation.

\begin{thm}\label{thm:maximal}
Let $f=\lambda$ or $\mu$ and fix a sequence $|a_n|\le1$,
$0<\alpha<B$, $B_0\ge0$ and $0<\eps<1/3$. Put
\[
            A_0(x)=\sum_{n\le x}|a_n|+x/(\log x)^{B_0}.
\]
There exists a set $\cE\subset\{3,4,\ldots\}$ such that
$\sum_{h\in\cE}(\log h)^A/h<\infty$ for every $A>0$.
For every sufficiently large $h\notin\cE$ and every
$h^\alpha\le x\le h^B$ we have
\begin{equation}\label{eq:maximal}
 \frac1{A_0(x)}\abs{\sum_{n\le x} a_n f(P(n)+h)}
 \ll_{P,\alpha,B,B_0,\eps}
     (\log h)^{-1/3+\eps}+
                   \frac{\lp(x^{d-1}/h)}{\log h}.
\end{equation}
For $\alpha>1/(3d)$ one can replace the first term by
$(\log\log h)^2/\log h$.
\end{thm}

The additional term in $A_0(x)$ makes the estimate meaningful
for any sequence. If $\sum_{n\le x}|a_n|\gg x/(\log x)^{B_0}$,
we can use this sum alone as the denominator, allowing
dependence on the lower bound. The shape of the support
plays no role.

\begin{proof}
Work on $H<h\le2H$ with $H$ a power of two.
Choose $0<\alpha'<\alpha$ and, for the sharper assertion,
$\alpha'>1/(3d)$. Divide the sum over $n$ into dyadic
intervals $(N,2N]$. The term $n=1$ and the intervals with
$N<H^{\alpha'}$ cost $O(H^{\alpha'-\alpha}(\log H)^{B_0})$
in total after normalisation. The remaining
$O_{\alpha,B}(\log H)$ intervals have
$H^{\alpha'}\le N\le (2H)^B$.

We have to avoid paying for a large mass beyond $x$ on the
last dyadic interval. Put a grid on each interval with
$O((\log H)^{B_0+4})$ points including both endpoints
and spacing at most $2N/(\log H)^{B_0+4}$. For each initial
portion $I'$ up to a grid point restrict the weights to
$I'$ and take
\[
   \sigma=\max\left(\frac1N\sum_{n\in I'} |a_n|,
                                (\log H)^{-B_0-2}\right).
\]
When $H\le N^d$ use \eqref{eq:tail} with
$t=(\log\log N)^2$, $C=2$ and $J=(H,2H]\cap\Z$.
For any $A'>0$ the sum on $I'$, divided by $\sigma N$,
has modulus
\[
           \ll_{P,\alpha,B,B_0}
         \frac{(\log\log H)^2+\lp(N^{d-1}/H)}{\log H}
\]
outside a proportion $O_{A',P,\alpha,B,B_0}((\log H)^{-A'})$.
The threshold is independent of $A'$.
For $N^d<H$ use \eqref{eq:poly} with $H\le N^{1/\alpha'}$.
In this application $\sigma\ge(\log N)^{-B_0-3}$ for large $H$.
If $\alpha'>1/(3d)$, then $H\le(N^d)^{3-\eta}$ for some
fixed $\eta>0$. We can use \eqref{eq:cubic} and Markov's
inequality at the threshold $(\log H)^{-2}$ in that case.

Discard the union of the exceptions for all tests. For the
remaining $h$ and any permitted $x$, take the full intervals
and the largest grid point at most $x$ on the final interval.
The omitted part has length at most $2x/(\log H)^{B_0+4}$,
and the sum of the masses $\sigma N$ used is at most
\[
         \sum_{n\le x}|a_n|+O(x/(\log H)^{B_0+2})\ll A_0(x).
\]
Use $\lp(N^{d-1}/H)\le\log 2+\lp(x^{d-1}/h)$ for
contributing intervals. This proves \eqref{eq:maximal}
and its variant. The discarded proportion is
$O_{A',P,\alpha,B,B_0,\eps}((\log H)^{B_0+5-A'})$ for
every $A'$. Use $A'>A+B_0+7$ and sum over dyadic $H$.
\end{proof}

Taking $P(n)=n^2$, $\alpha=1/5$, $B=1$ and $B_0=0$ gives
\eqref{eq:square}. To obtain the prime version, take
$B_0=1$ and set $a_n$ to zero off the primes.
The prime number theorem gives $A_0(x)\ll\pi(x)$.
This proves Theorem~\ref{thm:opening}.
More generally, if $0<\alpha<1/(d-1)$ and $\eta(h)\to0$,
we obtain
\[
      \sup_{h^\alpha\le x\le h^{1/(d-1)+\eta(h)}}
         \frac1{A_0(x)}\abs{\sum_{n\le x}a_n f(P(n)+h)}
       \longrightarrow0
               \qquad(h\to\infty,\ h\notin\cE).
\]
The two restrictions are distinct. A given integer can
belong to $\cE$, and for each given $h$ the interval of
allowed $x$ is bounded.

\section{Changing the signs at a summable set of primes}\label{sec:changes}

We turn to Theorem~\ref{thm:stable}. In this section
$H\le L$, $\log H/\log N\to d-1$, and $J\subset[1,L]$.
We use probabilities on $I\times J$ and write $m=P(n)+h$.
The ratio $\rho=H/L$ is $N^{-o(1)}$. Counting over the
whole height range gives $\Prob(p\mid m)\ll1/(\rho p)$.
This need not be summable uniformly for the primes where
the sign changes. We first remove the factor $1/\rho$
except for primes close to the height itself.

\begin{lem}\label{lem:incidence}
For each fixed $0<\delta<1/4$, once $N$ is large enough
depending on $\delta$ and the sequence $H$,
\begin{align}
  \Prob(b\mid m)&\ll_P 1/b \qquad(1\le b\le M N^{-\delta}),
                                           \label{eq:div}\\
  \Prob(\exists p>M N^{-\delta}: p\mid m)
            &\ll_P\delta+1/\log N .        \label{eq:verylarge}
\end{align}
The constants on the right can be taken independently of
$\delta$.
\end{lem}

\begin{proof}
For $b\le H$ count $h$ modulo $b$. For larger $b$ write
$m=bs$ with $s\asymp_P T_2=M/b$. Here
$N^\delta\le T_2\le N^{1+o(1)}$. If $h_0=\min J$, the
positive inverse branch $R$ of $P$ at infinity gives
\[
                        |n-R(bs-h_0)|\ll_P\rho.
\]
There are $O_P(1)$ possibilities for $n$ per $s$. We will
show that the fractional parts of $R(bs-h_0)$ have
discrepancy $O_{P,\delta}(N^{-b_\delta})$ for some
$b_\delta>0$ on a fixed range
$c_1 T_2\le s\le c_2 T_2$ covering the cofactors, with
$c_1,c_2$ depending only on $P$. Since $\rho=N^{-o(1)}$,
the number of pairs is then $O_P(\rho T_2)=O_P(NH/b)$.

Write $P(x)=A_d x^d+B_d x^{d-1}+\cdots$ and
$b_* = B_d/(dA_d)$. We have
\begin{equation}\label{eq:inverse}
       R(y)=A_d^{-1/d}y^{1/d}-b_*+O_P(y^{-1/d}),
\end{equation}
with the error differentiable to each fixed order $j$
at cost $O_{P,j}(y^{-1/d-j})$. Indeed write
$R(y)=y^{1/d}B(y^{-1/d})$ and apply the analytic implicit
function theorem at the positive simple root of
$A_d B(0)^d=1$. Thus for $x\asymp T_2$ the $j$th
derivative of $R(bx-h_0)$ has modulus
$\asymp_{P,j} N T_2^{-j}$ for each $j\ge1$ fixed.
The leading power has no vanishing derivative and
$h_0\le L=o(M)$.

Take $j=\lceil \log N/\log T_2+1/2\rceil$.
For large $N$ we have $2\le j\le 2+1/\delta$ and
$T_2^{-3/2}\le N T_2^{-j}\le T_2^{-1/2}$. Put
$K=\floor{T_2^{1/(8j)}}$. For each integer frequency
$1\le r\le K$ apply $j-2$ van der Corput differences with
positive steps at most $K$. With steps $u_1,\ldots,u_{j-2}$,
the resulting second derivative has magnitude comparable to
\[
           r u_1\cdots u_{j-2} N T_2^{-j}.
\]
This follows by integrating the $j$th derivative of constant
sign over the box of steps. The quantity lies between
$T_2^{-3/2}$ and $T_2^{-3/8}$. For a second derivative
of size $\Lambda$ the normalised sum on any subinterval
is $O_{P,j}(\sqrt\Lambda+1/(T_2\sqrt\Lambda))$ by the
second derivative test. This gives a power saving which
survives the $j-2$ square roots and diagonal terms $O(1/K)$.
The Erd\H os--Tur\'an inequality gives the claimed discrepancy.
All constants in this step are uniform for the finite set of
orders $j$ at fixed $\delta$. When the discrepancy is at
most $\rho$ its implied constant no longer enters
\eqref{eq:div}.

For \eqref{eq:verylarge} write $m=ps$ with
$s\ll_P N^\delta$. For fixed $n,s$, the prime $p$ lies in
an interval of length $H/s\gg N^{1/2}$. The upper bound
sieve gives $O(H/(s\log N))$ possibilities. For instance
apply Lemma~\ref{lem:bonf} with primes from $Y_0$ up to
a dyadic number comparable to $N^{1/100}$ and count
multiples, since $p$ exceeds this cutoff. The boundary
error is $O(N^{8/100})$. Sum over $s$ and $n$.
\end{proof}

\subsect{Proof of the forward implication of Theorem~\ref{thm:stable}}
Let $\cP'$ be the set of primes where $g$ differs from
$\lambda$. By Lemma~\ref{lem:incidence},
\[
  \lim_{w\to\infty}\limsup_{N\to\infty}
       \sup_J\Prob(\exists p\in\cP',\ p>w,\ p\mid m)=0.
\]
Indeed use the tail of $\sum_{p\in\cP'}1/p$ up to
$M N^{-\delta}$, then let $\delta\to0$.
For the remaining finitely many primes, outside a set of
probability at most $\sum_{p\le w}p^{-k}+o(1)$ all valuations
are below $k$. The factor $g(m)\lambda(m)$ is then, up to
the tail already bounded, a function of $m$ modulo
$\prod_{p\le w}p^k$. Each term in its finite Fourier
expansion is a product of an exponential in $P(n)$ and
one in $h$, so can be included in the two weights in
\eqref{eq:cut}. Apply Theorem~\ref{thm:tail} with $w,k$
fixed, then let $k$ and finally $w$ tend to infinity.
This proves the claim.

\section{Large primes occurring in just one entry}\label{sec:primes}

We will prescribe signs at primes dividing exactly one entry
of $I\times[1,H]$. This use of large prime factors to
disturb polynomial means goes back to Klurman
\cite[Proposition~1.1 and Lemma~2.1]{Klu}. See also
\cite[Theorem~12.1]{Pou} for primes attached to individual
directions in a binary form. Here we must count such primes
in a thin union of intervals. We need the count uniformly
even when $L/H$ tends to infinity arbitrarily slowly.

\begin{lem}\label{lem:private}
Suppose $L N^{-1/64}\le H\le L$. Write
$D=L/H$, $T_3=D^{1/(10d)}$.
There are
\begin{equation}\label{eq:private}
                \gg_P NH\,\frac{1+\log D}{\log N}
\end{equation}
pairs $(n,h)\in I\times([1,H]\cap\Z)$ with
$P(n)+h=pt$, $p$ prime, $1\le t\le T_3$, such that
$p$ divides no other entry of this array.
In particular $p\gg_P M/T_3$ and occurs to exponent one.
\end{lem}

\subsection{Primes near the graph of the polynomial}

Use the inverse $R$ in \eqref{eq:inverse}. For fixed
$1<c_1<c_2<2$ let
\[
  \cI_t=[P(c_1N)/t,P(c_2N)/t],\qquad X=M/t.
\]
We first claim that uniformly for $1\le t\le T_3$ and
$1\le r\le N^{1/32}$,
\begin{equation}\label{eq:primeexp}
     \sum_{p\in\cI_t}(\log p)e(rR(tp))\ll_P X N^{-1/8},
\end{equation}
with dependence also on $c_1,c_2$.
The prime powers of exponent at least two cost
$O_P(\sqrt X(\log X)^2)$. We may therefore replace the
prime weights by the von Mangoldt function $\Lambda$.
Use Vaughan's identity (see \cite[Chapter~13]{IK})
with $U=V=X^{1/6}$,
\[
 \Lambda=\mu_{\le U}*\log+\Lambda_{\le V}
     -\mu_{\le U}*\one*\Lambda_{\le V}
     +\mu_{>U}*\one*\Lambda_{>V}.
\]
It follows from $\log=\one*\Lambda$ and $\mu*\one=\delta_1$.
The second term vanishes at this height.

In the first and third terms fix the product $a\le X^{1/3}$
of the restricted factors. The remaining variable has scale
$B=X/a$. By \eqref{eq:inverse} the second derivative of the
phase in this variable has size $rN/B^2$. The second
derivative test on any subinterval gives, after division by $B$,
\[
                 \ll_P \sqrt{rN}/B+(rN)^{-1/2}.
\]
Partial summation handles the logarithm. The outer
coefficients are bounded by a fixed divisor function times
a logarithm, so summing over $a$ costs $N^{o(1)}$ in the
normalised bound. This suffices as $B\ge X^{2/3}$ and
$X\ge N^{d-1/(640d)}$.

In the last term group the unrestricted factor with the one
from $\mu_{>U}$. After splitting into dyadic pieces and
interchanging variables when needed we get
\[
 \sum_{a\asymp B}u_a
    \sum_{\substack{b\asymp E\\ab\in\cI_t}}v_b e(rR(tab)),
 \qquad B\ge E\gg X^{1/6},\quad BE\asymp_P X,
 \qquad |u_a|,|v_b|\ll N^{o(1)} .
\]
Apply Cauchy--Schwarz in $a$ and expand. For $b\ne b'$ the
second derivative in $a$ of the phase difference has size
\[
                     \asymp_P \frac{rN}{B^2}\frac{|b-b'|}{E}.
\]
To see this, differentiate $\partial_a^2 R(tab)$ once in
$b$ before integrating from $b'$ to $b$. The leading term
has nonzero coefficient $A_d^{-1/d}(1/d)^2(1/d-1)$
and size comparable to $N/(B^2 E)$.
The error from \eqref{eq:inverse} is smaller by a factor
$O_P(N^{-2})$. The restrictions on $a$ intersect in an
interval. The second derivative test therefore bounds the
square of the sum divided by $(BE)^2$ by
\[
           \ll N^{o(1)}
             \left(\frac1E+\frac{\sqrt{rN}}B
                                  +\frac1{\sqrt{rN}}\right),
\]
since the average of $(E/|b-b'|)^{1/2}$ off the diagonal
is bounded. With $B\gg_P\sqrt X$, the indicated ranges
make this $O_P(N^{-1/4})$ with room for all dyadic losses.
This proves \eqref{eq:primeexp}.

Choose a small positive $c_3=c_3(P)$.
The condition
\begin{equation}\label{eq:fraction}
               \{R(tp)\}\in[c_3/D,2c_3/D]
\end{equation}
for $p\in\cI_t$ gives $n=\floor{R(tp)}\in I$
and $1\le h=tp-P(n)\le H$. Indeed $0<P'(x)\ll_P L$
on the relevant range and $h$ is a positive integer.
The prime number theorem gives total logarithmic weight
$\asymp_P X$. By the Erd\H os--Tur\'an inequality for
these positive weights and \eqref{eq:primeexp}, the
discrepancy is
\[
       O_P(N^{-1/32}+N^{-1/8}\log N)=o(1/D).
\]
Thus \eqref{eq:fraction} supplies
$\gg_P M/(Dt\log N)$ candidates for each $t$.

\subsection{Excluding repeated prime factors across entries}

\begin{proof}[Proof of Lemma~\ref{lem:private}]
Suppose first that $D$ exceeds a sufficiently large
constant depending on $P$. Take $c_1=13/10$, $c_2=17/10$,
and use squarefree $t\le T_3$. Their sum of reciprocals
is $\gg 1+\log T_3$ by the positive density of squarefree
integers. This gives \eqref{eq:private} before removal of
collisions. No entry can have two such primes since each
is larger than the square root of the largest entry.

Suppose $P(\ell)+k=ps$ is a second entry with the same prime.
Then $s\ll_P T_3$. With $\alpha=(s/t)^{1/d}$,
\begin{equation}\label{eq:privatecollision}
     \ell=\alpha n+b_*(\alpha-1)+O_P(1/D+1/N).
\end{equation}
Indeed, $P(x)=A_d(x+b_*)^d+O_P(N^{d-2})$ on the range
in question and $s/t$ is bounded above and below.
Also $1/2<\alpha<2$ for large $N$ since $n$ stays in
the interior. If $\alpha$ is rational, the reduced
denominator of $s/t$ divides squarefree $t$ and is a
$d$th power. Thus $\alpha$ is an integer and equals one.
Then the entries agree since the gaps of $P$ on $I$ exceed
$L$ for large $N$.

For irrational $\alpha$ and any $j\ge1$ we have
$\normT{j\alpha}\gg_d1/(t j^{d-1})$. Take the nearest
integer $u$ to $j\alpha$ and factor the nonzero integer
$s j^d-t u^d$. Consequently the fractional parts of
$\alpha n+b_*(\alpha-1)$ for $n$ in a block of
$K=\floor{D^{1/(2d)}}$ consecutive integers are spaced by
$\gg_d 1/(T_3 K^{d-1})$. This is larger than the allowed
interval in \eqref{eq:privatecollision} for sufficiently
large $D$. The union over $s,t$ discards at most
\[
  O_P(T_3^2(N/K+1))=O_P(ND^{-3/(10d)})
\]
rows.

Counting all $H$ entries of a discarded row could be too
expensive when $D$ grows slowly. Instead, for fixed $n,t$
the candidate primes lie in an interval of length $H/t$
which exceeds $N^{1/2}$. The upper sieve bound used in
\eqref{eq:verylarge} gives $O_P(H/(t\log N))$ candidates.
Thus the fraction lost is $O_P(D^{-3/(10d)})$.
Choose the lower threshold for $D$ so that this is at most
one half.

For bounded $D$, take $t=1$ and
$2^{1-1/d}<c_1<c_2<2$. The same discrepancy argument
gives $\gg_P NH/\log N$ entries that are primes exceeding
half of the maximum entry of the array. Each can divide
only an equal entry, and different entries have different
values by the gap bound. This suffices in the bounded range.
\end{proof}

\subsection{Failure of stability below the threshold}

Suppose the first condition of Theorem~\ref{thm:stable} fails.
For some $0<\delta<1/64$ there is a subsequence on which
$H\le L N^{-2\delta}$. Use the larger width
$H_*=\floor{L N^{-\delta}}$.
By Lemma~\ref{lem:private} a proportion $\gg_{P,\delta}1$
of its entries have distinct prime divisors occurring
nowhere else in the array. The total reciprocal cost of
these primes is at most
\[
             \ll_P NH_*\frac{(L/H_*)^{1/(10d)}}{M}
                 \ll_P N^{-\delta(1-1/(10d))}.
\]
Choose successive scales on this subsequence so that the
sum of the costs is arbitrarily small and all the selected
primes exceed every entry of every earlier array.

Starting from $\lambda$, fix the signs of all other primes up
to the largest entry at each stage, preserving earlier choices.
The cofactors of the selected primes now have fixed signs.
We may prescribe either $+1$ on every selected entry or $-1$
on every such entry, leaving all other entries unchanged.
The two possible normalised sums with constant weights differ
by twice the selected proportion. Choose the one of larger
absolute value. All later choices preserve it. This defines
one completely multiplicative sign $g$. Divide $[1,H_*]$
into consecutive intervals of length $H$ and a remainder
of relative size at most $H/H_*=o(1)$. At least one full
interval keeps a mean bounded away from zero in modulus.
This proves the reverse implication of
Theorem~\ref{thm:stable}.

\section{One sign for all the widths}\label{sec:signs}

To prove the lower bound of Theorem~\ref{thm:sharp} we want
the prescribed prime signs to pass strong analytic tests.
A prescription constant across all selected entries could
give a large sum over the primes. Instead we encode a
product of two independent random signs, one for the row
and one for the column. This keeps the weighted sum large
while controlling the prime sums by two applications of
Khintchine's inequality.

\subsection{Consistent choices on nested arrays}

Arrange a sequence of stages in which every eligible $P$
occurs infinitely often. At stage $j$ choose $N=N_j\ge2^j$
sufficiently large for its polynomial. For every integer
$H$ from $H_0=\lceil L N^{-1/80}\rceil$ to $L$, reserve
the entries and primes of Lemma~\ref{lem:private} in the
array with $1\le h\le H$. If the same prime were reserved
for two different entries, both entries would be in the
larger of the two arrays, contradicting uniqueness there.
Conversely no entry can receive two such primes, since
each exceeds the square root of the largest entry of the
full array. The union of the prescriptions therefore pairs
distinct primes with distinct entries.

Choose scales so that the smallest reserved prime of a
stage is more than five times the largest entry of all
earlier stages. Every occurrence of a reserved prime in
the current full array has cofactor smaller than the
smallest reserved prime there, since this smallest prime
itself exceeds the square root of the maximum entry.

Give all unreserved primes independent fair signs.
Independently at each stage choose independent fair signs
$a_n,b_h$ for the rows and columns. For the prime $p$
reserved for $(\ell,k)$ with $P(\ell)+k=pt$, put
\[
                          g(p)=a_\ell b_k g(t),
\]
and extend by complete multiplicativity. The cofactors
use only unreserved or earlier prime signs.

\subsect{Later occurrences within the array}
Condition on all unreserved signs and the choices at
earlier stages. In the sum with weights $a_nb_h$ each
reserved entry contributes $+1$. An entry without any prime
reserved at this stage contributes a fixed sign times
$a_n b_h$. A nonreserved entry containing the prime assigned
to $(\ell,k)$ contributes a fixed sign times
\[
                             a_n a_\ell b_h b_k .
\]
Here $n\ne\ell$ since $p>L$, and $h\ne k$ since otherwise
both entries would have been present when $p$ was reserved.
The four signs are distinct. A given monomial of this form
comes from at most four entries, since the current row and
column can each be only one of two indices.
Distinct monomials are orthogonal. Thus the sum over
nonreserved entries in the first $H$ columns has mean
zero and variance at most $4NH$.

By Chebyshev's inequality, the probability of losing more
than half of the bound \eqref{eq:private} for at least
one of the indicated widths is
\[
       \ll_P\sum_{H_0\le H\le L}\frac{(\log N)^2}{NH}
          \ll_P(\log N)^3/N .
\]
We may make this at most $2^{-j}$ in choosing $N_j$.
By Borel--Cantelli, almost surely all sufficiently late
stages work simultaneously for those widths.

For $H<H_0$ divide the first $H_0$ columns into
$\lceil H_0/H\rceil$ consecutive pieces, the last possibly
incomplete. One piece contributes at least the total
divided by that number. If it is incomplete, enlarge it to
an interval of length $H$ inside $[1,L]$, choosing the added
column signs to make their contribution nonnegative.
We keep at least half the normalised gain at $H_0$, which
is bounded below in terms of $P$. This proves
\eqref{eq:lower} for the resulting random sign almost surely.

\subsection{Analytic estimates for the same sign}

A dyadic block $X<p\le2X$ contains reserved primes from
at most one stage. For any deterministic complex coefficients
$c_p$ and integer $k\ge1$ we have
\begin{equation}\label{eq:khin}
   \norm{\sum_{X<p\le2X} c_p g(p)}_{L^{2k}(\Prob)}
       \ll k \left(\sum_{X<p\le2X}|c_p|^2\right)^{1/2},
\end{equation}
with an absolute constant. On the unreserved primes this
follows from Khintchine's inequality with factor $O(\sqrt k)$.
For the remaining primes condition as above, so all cofactors
are fixed. The sum is a bilinear form in two independent
families of signs. Apply Khintchine to the rows,
Minkowski to the sum of squares of the row coefficients
in $L^k$, and Khintchine to the columns. Each family
costs $O(\sqrt k)$, and the sum of squares of the matrix
entries is the sum of $|c_p|^2$ since the assigned entries
are distinct. Remove the conditioning and combine the
two parts by the triangle inequality.

It follows almost surely that, for all dyadic $X$, characters
$\chi$ modulo $q$ and real $u$,
\begin{equation}\label{eq:primecharacter}
 \sup_{X\le y\le2X}
     \abs{\sum_{X<p\le y}g(p)\chi(p)p^{-iu}}
     \ll_g \sqrt X\,\log(2Xq(2+|u|)).
\end{equation}
Indeed, use \eqref{eq:khin} with $k$ comparable to a
large multiple of $\log(2Xq(2+|u|))$. With a sufficiently
large constant in the deviation, Markov's inequality gives
probability at most $(2Xq(2+|u|))^{-10}$ for a single test.
Test integer endpoints, all characters, and a mesh of
step $X^{-2}$ in each unit interval of $u$. This costs
$O(qX^3)$ tests per block, modulus and unit interval.
The probabilities are summable, the interpolation error
is $O((\log(2X))/X)$ and finitely many exceptions are
absorbed in the random constant.

On $\Re z=\sigma\ge1/2+\eta$ the series for the logarithm
of the Euler product of $F_g(z,\chi)$ now converges locally
uniformly. Prime powers of exponent at least two contribute
$O_\eta(1)$. Put $u=\Im z$, $Q_0=3q(2+|u|)$ and take
$R$ dyadic of order $\log Q_0$. Primes up to $R$ cost
$O(\sqrt R)$. For the others partial summation using
\eqref{eq:primecharacter} gives
\[
   \ll_g\sum_{\substack{X\ge R\\ X\ {\rm dyadic}}}
         X^{-\eta}\log(XQ_0)
     \ll_{\eta,g}R^{-\eta}\log(RQ_0).
\]
Thus the logarithm has modulus $o(\log Q_0)$ uniformly as
$Q_0\to\infty$. Its exponential agrees with the Dirichlet
series on $\Re z>1$, gives a zero-free continuation, and
satisfies \textup{(A)}.
The probability-one events in both parts of the construction
hold together, completing Theorem~\ref{thm:sharp}.

The example locates a limitation of a particular route to
polynomial Chowla. Even the single-frequency power saving
\eqref{eq:oneA} can coexist with the lower bound
\eqref{eq:lower} for two independent weights. Determining
the unweighted mean of $\lambda(n^2+1)$ calls for information
beyond the averaged estimates proved here.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
developing the arguments, drafting the manuscript, checking
the references and conducting internal reviews. These are
proposed proofs. No part is claimed to have been verified
and understood by a human. The results in this paper have
not been formally verified in Lean.

\end{document}